\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\Sch}{\mathrm{Sch}}
\newcommand{\flatmetric}{\mathrm{flat}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\title{Finite interior-tail discrimination of Schwarzschild spacetime\\
against smooth static and time-dependent scalar potentials}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\ ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 (Revision 3)}
\begin{document}
\maketitle
\begin{abstract}
We ask whether a finite calibrated record of strictly interior retarded
scalar propagation can distinguish a fixed exterior Schwarzschild
region from flat spacetime with an unknown shared scalar potential.
For a massless field in vacuum, the quadratic and cubic separation
terms cancel in the full Hadamard tail, whose first nonzero
Schwarzschild term is quartic. Using established corrected local
Green-function coefficients, positive smooth source--readout pairs
of unit physical integral, and fixed bounded-jet priors, we retain
the sharp $\Theta(T^4)$ minimax sup-norm separation at short scale
$T$ for 36 settings against a static scalar potential. For a
time-dependent potential bounded in spacetime $C^5$, we obtain the
same sharp order with 70 spacetime translations plus either a
second-scale setting or, with a symmetric profile, a radially
boosted setting. For the fixed symmetric profile, a different
predetermined menu of only fourteen unit-scale settings---seven
unboosted and seven with radial velocity $15/17$---also achieves
$\Theta(T^4)$. An exact degree-four spacetime moment annihilator
of the physical first-Born probability preserves the curved
orientation contrast, while the individual readings enforce
local potential magnitude $O(T^2)$ and hence an all-order
nonlinear remainder $O(T^6)$ on attempted close fits. In contrast, for every fixed positive
spacetime derivative cap, the original 36-setting curved record
has an exact common nonstationary flat alias at every sufficiently
small $T$, with physical $C^5$ norm $O(T)$ tending to zero.
The alias follows from an invertible first-moment map and a
contraction for the true nonlinear retarded response, not truncated
matching. The single-reading exact constant alias for the static
prior also remains valid. All comparisons exclude front observations
and data-fitted gains, and are uniform over allowed $T$-dependent
competitors. They establish menu-specific response separation and
failure, not optimal cardinality, new Hadamard coefficients,
unrestricted metric reconstruction, or detector feasibility.
\end{abstract}

\section{Introduction}
Local retarded tails probe propagation inside a light cone, in contrast to
the direct singularity on a null front. The vacuum scalar Hadamard
coefficients, including their off-diagonal contributions, are known
\cite{andersonhu,aherr1,aherr2,owgeo,owtransport,casals}. In four-dimensional
Ricci-flat spacetime the full massless tail vanishes through third separation
order \cite{owgeo}. In Schwarzschild spacetime the individual coincidence
limits satisfy $[v_0]=0$ and $[v_1]=M^2/(15r^6)$. A flat scalar potential
$U$ instead has $[v_0]=U/2$ and $[v_1]=U^2/8-\Delta U/24$ in the
conventions below. Indeed a point value of $U$ and its Laplacian can be
adjusted independently locally. If the coincidence function $[v_0]$
vanishes identically on an open set, then $U=0$ there; this cannot be
inferred from finitely many complete interior tail averages. Nor does
$[v_1]\ne0$ imply a quadratic physical tail.

The question of this paper is whether a finite, strictly timelike,
positive-smear record of the \emph{full} retarded kernel suffices to
exclude every flat scalar potential within a common bounded-jet prior.
The target is a fixed exterior Schwarzschild center, not a continuous
family of unknown metrics. We first retain the static prior and the
36-setting construction: 35 spatially translated readings at one
short scale and a single reading at twice that scale.
Translations coalesce at the center as $T\downarrow0$; they are not
measurements on an open continuum. An actual uniform control of the
nonlinear retarded response is essential: an $O(T^2)$ estimate using
only the global potential cap would swamp the quartic target.
Instead the same 35 readings enforce small local potential magnitude,
making the actual remainder negligible.

Section~\ref{sec:dyn} removes the stationarity premise on the scalar
nuisance, while keeping the same calibrated curved model and
strictly interior physical tests. Seventy spacetime translations
and one additional scale or orientation suffice under a uniform
spacetime $C^5$ cap. Section~\ref{sec:fourteen} then constructs a
fourteen-setting menu in the symmetric-profile two-orientation
access class. It uses an exact polynomial annihilator and an
affine constraint from the same individual readings, rather than
reconstructing all seventy spacetime jet coefficients. A distinct
change caused by the enlarged nuisance class is a failure of the
old menu itself: its entire curved response vector has an exact
common nonstationary flat alias for every fixed positive cap,
with an unscaled physical $C^5$ norm tending to zero. This is a
nonlinear retarded identity, not merely a degeneracy of the
linearized static constraint. Thus the static proof and the
new dynamical comparison have different access contracts.

The closest coefficient computations are the corrected Anderson--Hu
Hadamard--WKB expansion and the covariant treatment of Ottewill--Wardell
\cite{andersonhu,aherr1,aherr2,owgeo,ownongeo,owtransport}. We use those
coefficients, not claim priority for them. The operational distinction
is also different from our earlier fixed-FLRW coupling problem
\cite[Secs.~9--11]{j191public}: there exact scalar aliases exist for a variable
coupling with two possible bounded static nuisances and no spatial
derivative cap. Section~\ref{sec:scope} details the comparison and the
scope of the present result. We do not assert exhaustive priority for
the finite-menu construction.

\section{Calibrated comparison and the finite menu}\label{sec:model}
Use signature $(-,+,+,+)$ and geometrized units. Fix $M>0$ and a point
$p$ at an exterior Schwarzschild radius $r>2M$. Write $f=1-2M/r$ at
$p$; the metric has radial part $-f(\widehat r)\dd t^2+
f(\widehat r)^{-1}\dd\widehat r^2$ and angular part
$\widehat r^2\dd\Omega^2$. Choose a time-independent spatial chart and
rescaled static time
\[
 \tau=\sqrt f(t-t_p),\qquad X_1=(\widehat r-r)/\sqrt f,
\]
with $X_2,X_3$ tangential coordinates whose differentials at $p$ are
$r$ times an orthonormal angular coframe. Take $p=(0,0)$ in the chart;
$g(p)=\eta$. The observer at fixed spatial coordinates need not be
geodesic. The curved operator is $P_g=\Box_g$ (a massless scalar; the
curvature coupling is immaterial since the Ricci scalar vanishes).
The competing flat chart is inertial with $P_U=\Box_\eta-U(X)$.
The legal potentials are real smooth static functions with
\begin{equation}
 \max_{|\beta|\le5}\sup_{X\in\mathcal O}|\partial^\beta U(X)|\le K,
 \label{eq:prior}
\end{equation}
for a fixed $K\ge0$ and a fixed open spatial aperture $\mathcal O$
containing $0$. Here $\beta$ is a spatial multiindex. The potential
is shared by all queries, and may be chosen adversarially separately
for each $T$. We allow signed potentials. Outside the local causal
support the extension of $U$ is irrelevant by finite propagation;
for existence of the flat retarded pairing one can use a smooth
bounded truncation agreeing with it there. The legal set contains
$U=0$.

Fix the fundamental-solution convention $P G_{\rm ret}=-\delta_g$, where
$\delta_g$ is the invariant delta. In a sufficiently small causally
convex normal neighborhood of $p$,
\begin{equation}
 G_{\rm ret}(q,q')=\frac{\theta_+(q,q')}{4\pi}
 [D(q,q')\delta(\sigma)-V(q,q')\theta(-\sigma)],
 \label{eq:had}
\end{equation}
where $D=\Delta_{\rm VV}^{1/2}$ is the van Vleck factor and $\sigma$ is
half the signed squared geodesic distance. The usual transport
coefficients give the local expansion $V\sim\sum_{n\ge0}v_n\sigma^n$;
only a finite-order expansion is used here. Causal convexity ensures
that the physical retarded kernel, not a boundary inverse of an
artificial box, is used.

Take a fixed nonnegative $b\in C_c^\infty(\R^4)$ of coordinate
integral one, supported in the closed Euclidean ball of radius
$\epsilon=1/16$. For instance set $b(z)$ proportional to
$\exp[-1/(1-|z|^2/\epsilon^2)]$ for $|z|<\epsilon$ and zero otherwise.
Let $h\in\{1,2\}$, $a\in\R^3$ be a prescribed dimensionless
spatial center, and use early and late centers
$c_-=(0,Ta)$ and $c_+=(hT,Ta)$. With $j_g=\sqrt{-\det g}$, define
\begin{equation}
 B^g_{c,h,T}(q)=\frac{(hT)^{-4}b((q-c)/(hT))}{Z^g_{c,h,T}},
 \quad Z^g_{c,h,T}=\int b(z)j_g(c+hTz)\dd^4z .
 \label{eq:bump}
\end{equation}
For flat space $j_\eta=1$ and $Z^\eta=1$. Write $J=B_{c_-,h,T}$ and
$F=B_{c_+,h,T}$ in the respective model. Both are nonnegative and have
exactly unit integral with respect to physical volume. The shape,
width and chart centers are fixed; this deterministic volume
normalization is part of calibration, not a gain fitted to data.

Our scalar response in calibrated units is
\begin{equation}
 R_{a,h}(T)=-4\pi\int F(q)G_{\rm ret}(q,q')J(q')
                  \dd\mathrm{vol}(q)\dd\mathrm{vol}(q').
 \label{eq:reading}
\end{equation}
Indeed each endpoint pair has $\tau-\tau'\in[7hT/8,9hT/8]$ and
$|X-X'|\le hT/8$. The straight chart segments have strictly future
timelike directions with a fixed flat margin, which persists for
small $T$ by smoothness of $g$ at $p$. The finite menu below is
contained in a common $O(T)$ causal diamond inside the fixed
causally convex normal neighborhood. For example the central
endpoints $(-4T,0),(6T,0)$ encompass all of its supports for small
$T$. Consequently the direct term in \eqref{eq:had} vanishes exactly
on every product support and $\theta_+=\theta(-\sigma)=1$.
The response is exactly $\int F V J\,\dd\mathrm{vol}\dd\mathrm{vol}'$,
not a direct-front reading.

The predetermined menu is
\begin{equation}
 \mathcal M=\{(\alpha/4,1): \alpha\in\mathbb N_0^3,\ |\alpha|\le4\}\ \cup\ \{(0,2)\}.
 \label{eq:menu}
\end{equation}
It has $\binom{7}{3}+1=36$ settings. For each setting both source and
readout are independently applied with the above positive profiles.
Neither $a$ nor $h$ nor any profile is chosen using the responses.

\begin{theorem}[Sharp finite interior-tail separation]\label{thm:main}
Under \eqref{eq:prior}--\eqref{eq:menu}, there exist $c_*,C_*,T_0>0$,
depending only on the fixed exterior center, chart, aperture, cap, and
profile, such that for $0<T\le T_0$,
\begin{equation}
 c_*T^4\le
 \inf_{U\ {\rm legal}}\max_{(a,h)\in\mathcal M}
 \abs{R^{\Sch}_{a,h}(T)-R^{\flatmetric}_{a,h}(U,T)}
 \le C_*T^4 .
 \label{eq:main}
\end{equation}
In particular the separation is uniform over $T$-dependent
adversarial potentials in the same class. There is no positive
unscaled limiting gap. The observation uses no front-arrival
information.
\end{theorem}

The proof proceeds by computing the first accessible term of the
curved readings, bounding the actual flat retarded expansion,
then enforcing a shared polynomial constraint.

\section{The first accessible Schwarzschild coefficient}\label{sec:curv}
\subsection{Off-diagonal cancellation}
Set $I=C_{abcd}C^{abcd}=48M^2/r^6$ at coincidence and
$s^a=\sigma^{;a}$ at the unprimed argument. The expansion convention of
Ottewill--Wardell \cite[Appendix B]{owgeo} uses
$(-1)^p v_{n,a_1\ldots a_p}s^{a_1}\cdots s^{a_p}/p!$.
In vacuum for the massless scalar the relevant terms are
\begin{align}
 [v_0]&=0, &v_{0,a}&=0, &
 v_{0,ab}&=-g_{ab}I/720,\\
 v_{0,abc}&=-g_{(ab}I_{;c)}/480, &
 [v_1]&=I/720, &v_{1,a}&=I_{;a}/1440 .
\end{align}
The identity $g_{ab}s^as^b=2\sigma$ is exact. Hence
\begin{align}
 v_0&=-I\sigma/720+\sigma I_{;a}s^a/1440+O(|s|^4),\\
 v_1\sigma&= I\sigma/720-\sigma I_{;a}s^a/1440+O(|s|^4).
\end{align}
The displayed terms cancel, with no restriction to coincident arguments
or a single geodesic. At degree four the combined tensor is
\[
 v_{0,abcd}+6v_{1,(ab}g_{cd)}+6[v_2]g_{(ab}g_{cd)}
\]
contracted with four $s$ factors divided by $4!$; it is not any one
of these summands. This is the established full-tail cancellation,
not a new coefficient calculation.

For comparison the flat transport equations give
$(1+z\cdot\partial)v_0(x'+z,x')=U(x'+z)/2$, and thus
$v_0(x'+z,x')=\frac12\int_0^1 U(x'+\lambda z)\dd\lambda$.
The coincidence recurrence $4[v_1]=-[P_Uv_0]$ gives
$[v_1]=U^2/8-\Delta U/24$ as stated. It is precisely the distinction
between these separate transport coefficients and the complete V
that motivates the finite operational question.

\subsection{Corrected coordinate expansion}
We use the corrected Anderson--Hu table \cite{andersonhu,aherr1,aherr2},
not the uncorrected journal table. In their corrected
Hadamard formula the direct coefficient has denominator $4\pi$
and their $v_{\rm AH}$ has denominator $8\pi$ with a negative sign.
Thus in \eqref{eq:had}, $v_{\rm AH}=2V$.
The first erratum corrects the normalization and the signs of six
degree-five entries; the second doubles the original coordinate
coefficients. Both corrections are already included in Appendix B
of the corrected arXiv version: there is no further doubling.

Put $\delta t=t-t'$, $\delta r=\widehat r-\widehat r'$,
$\gamma$ the angular separation, and $c_\gamma=\cos\gamma-1$.
$\smash{c_\gamma}$ has weighted degree two. In the corrected full
$v_{\rm AH}$, the six degree-four coefficients, evaluated at the
unprimed radius and then frozen at $r$ at an error $O(T^5)$, are
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Monomial & Corrected coefficient in $v_{\rm AH}$\\
\midrule
$(\delta t)^4$ & $3M^2(2M-r)^3/(224r^{11})$\\
$(\delta t)^2c_\gamma$ & $27M^2(2M-r)^2/(280r^8)$\\
$(\delta t)^2(\delta r)^2$ & $-9M^2(2M-r)/(560r^9)$\\
$c_\gamma^2$ & $9M^2(2M-r)/(280r^5)$\\
$c_\gamma(\delta r)^2$ & $-9M^2/(280r^6)$\\
$(\delta r)^4$ & $3M^2/[1120(2M-r)r^7]$\\
\bottomrule
\end{tabular}
\end{center}
All lower weighted degrees vanish. With $d=\tau-\tau'$,
$u=X_1-X_1'$ and $w^2=(X_2-X_2')^2+(X_3-X_3')^2$, the transformations
are $\delta t=d/\sqrt f$, $\delta r=\sqrt f\,u$, and
$c_\gamma=-w^2/(2r^2)+O(T^3)$ uniformly in the shrinking region.
Dividing the corrected table by two therefore gives
\begin{align}
 H&=-\frac{3M^2 f}{2240r^8},\
 Q_4(d,u,w)&=H(5d^4+18d^2w^2-6d^2u^2\notag\\
 &\quad+3w^4-6u^2w^2+u^4),\\
 V_{\Sch}(q,q')&=Q_4(d,u,w)+O(T^5).
 \label{eq:quartic}
\end{align}
The remainder is uniform for both endpoints in the indicated $O(T)$
chart region, by the finite Taylor expansion of the smooth tail and
the smooth coordinate transformations. No infinite Taylor convergence
is required. The principal flat wave trace of $Q_4$ is zero, as
required by the field equation and the vanishing of lower degrees.

As a separate normalization check, the static-direction coefficient
in Ottewill--Wardell's non-geodesic calculation
\cite[Eqs.~(4.5d), (4.6)]{ownongeo}, at zero Reissner--Nordstr\"om
charge, is $-3M^2 f^3/(448r^8)$ for $(\delta t)^4$. Rescaling static
time gives $-3M^2 f/(448r^8)=5H$ for $d^4$, in agreement with
\eqref{eq:quartic}.

\subsection{Positive smear and physical volume}
Define $A$ as the average of $Q_4$ at dimensionless endpoint differences
under the product of unit bumps with centers $(0,0),(1,0)$ in flat
coordinates. On the support, $7/8\le d\le9/8$ and
$|u|,w\le1/8$, so the bracket in \eqref{eq:quartic} is bounded below
by
\begin{equation}
 5(7/8)^4-6(9/8)^2(1/8)^2-6(1/8)^4=11513/4096>0 .
\end{equation}
Since $H<0$, it follows that $A<0$ and $|A|\ge11513|H|/4096$.
This is a nonzero genuine smear moment, not a coincidence coefficient.

In the scaled variables the curved densities are
$b(z)j_g(c+hTz)/Z^g_{c,h,T}$. Because $j_g(p)=1$ and is smooth, each
is the corresponding flat density times $1+O(T)$ uniformly on the
support. More explicitly if $|j_g-1|\le c_jT\le1/2$ there, then
$|j_g/Z-1|\le4c_jT$. Their product therefore changes the leading
$O(T^4)$ average only by $O(T^5)$. Homogeneity of $Q_4$ and
translation cancellation in the endpoint differences yield
\begin{equation}
 R^{\Sch}_{a,h}(T)=h^4 AT^4+\rho_{a,h}(T),\qquad
 |\rho_{a,h}(T)|\le C_S T^5
 \label{eq:curvread}
\end{equation}
for the entire menu and a finite uniform $C_S$. This constant
comes from local smooth Taylor, coordinate, and volume bounds;
no numerical value or hardware threshold is asserted. It is
independent of the flat potential.

\section{Actual retarded flat expansion with a local error bound}
\label{sec:born}
The free positive cone kernel for $\partial_\tau^2-\Delta_X$ is
$G_0(\tau,X)=\delta(\tau-|X|)/(4\pi|X|)$. For bounded $U$ the
retarded inverse on a bounded time slab is the actual Volterra
series
\begin{equation}
 G_U=\sum_{m\ge0}(-1)^mG_0(UG_0)^m .
 \label{eq:volterra}
\end{equation}
This is an operator equality on slab $L^2$: the free sine
propagator has spatial $L^2$ norm bounded by elapsed time, so
the time-convolution majorant for $(G_0U)^m$ has integrated norm
at most $\|U\|_\infty^m L_{
m slab}^{2m}/(2m)!$ on a slab of
length $L_{
m slab}$. The series converges in norm and solves
the causal integral equation with the correct zero past data.
Uniqueness identifies it with the physical retarded inverse.
For a potential only bounded locally, first cut off smoothly
on the aperture, agreeing on an open neighborhood of the
relevant causal supports; the response is unchanged by finite
speed. No derivative bound is used in this Volterra step.

For time difference $s$ and spatial distance $R_x$, put
$\ell^2=s^2-R_x^2$. The free retarded convolutions satisfy
\begin{equation}
 G_0^{*(m+1)}=\frac{\theta(s-R_x)(s^2-R_x^2)^{m-1}}
 {4\pi\,2^{2m-1}(m-1)!m!},\qquad m\ge1.
 \label{eq:convolution}
\end{equation}
For $m=1$ this follows by integrating the two null deltas in
the rest frame of timelike endpoints: the time and radius
are both $s/2$ and the integral is $1/(8\pi)$.
Lorentz invariance gives the same interior value for any
timelike pair. Distributionally,
$(\partial_s^2-\Delta)\theta(s-R_x)=2\delta(s-R_x)/R_x$,
which verifies the retarded $m=1$ kernel including its boundary.
For $k\ge1$,
$(\partial_s^2-\Delta)(s^2-R_x^2)^k=4k(k+1)(s^2-R_x^2)^{k-1}$.
Multiplication by $\theta(s-R_x)$ gives the corresponding
distributional identity without extra cone terms: the polynomial
vanishes on the cone and the normal there is null. At the tip
these locally integrable functions yield no point source, as can
also be checked by excising a small ball and letting its radius
vanish. Induction on $m$ and retarded uniqueness prove
\eqref{eq:convolution}.

\begin{lemma}[First Born probability and uniform remainder]
\label{lem:flat}
There exist compactly supported probability measures $\mu_1,\mu_2$
on scaled spatial coordinates, independent of $T,U$, with all their
menu translations supported in $B_5=\{y:|y|\le5\}$, such that
\begin{align}
 R^{\flatmetric}_{a,h}(U,T)
 &=\tfrac12\int U(T(a+y))\dd\mu_h(y)+e_{a,h},\
 |e_{a,h}|&\le C_B T^2 S_T^2,\
 S_T&=\sup_{|y|\le5}|U(Ty)|\le K .
 \label{eq:born}
\end{align}
For small $T$ one can take $C_B=(9/4)^2/8$.
\end{lemma}
\begin{proof}
The free term in the response is zero. For timelike endpoints the
positive first-insertion measure is
$8\pi G_0(q-z)G_0(z-q')\dd^4z$, of mass one by
\eqref{eq:convolution}. It is a well-defined intersection measure
on the smooth two-sphere of simultaneous null separation in the
endpoint rest frame; the two cones intersect transversely.
Average this measure over the two positive unit flat bumps at $a=0$
and push it forward by $z\mapsto X_z/T$.
Translation invariance of the free kernel shifts this law by $a$,
and the scaling of each free kernel as $T^{-2}$ and insertion
volume as $T^4$ makes the scaled law independent of $T$.
Since $U$ is static, only this spatial probability law is needed.
The $m=1$ term of \eqref{eq:volterra}, multiplied by $-4\pi$,
is exactly the first term of \eqref{eq:born} with positive
factor $1/2$.

Every insertion in a retarded chain is in the flat causal
interval of its endpoint pair. All such insertion spatial
coordinates satisfy
$|X_z|\le |X_{q'}|+\tau_q-\tau_{q'}<5T$ in the menu,
since $|a|\le1$, $h\le2$ and endpoint widths are at most $T/8$.
Thus the magnitude of every inserted potential is bounded by
the \emph{local} $S_T$. Ordered integration of the positive free
cone measures, or domination as positive distributions paired
with nonnegative endpoint tests, gives the bound
$S_T^m G_0^{*(m+1)}$ on the absolute $m$-insertion contribution.
In particular this argument does not multiply distributions
at coincident external endpoints. On the strict timelike
product supports \eqref{eq:convolution} has bounded ordinary
densities, so the dominated series of smeared contributions
is absolutely summable; its sum is the actual kernel pairing
by the operator convergence of \eqref{eq:volterra}.
The same distributional domination together with smoothness of
the actual interior tail yields a pointwise interior remainder
bound if needed.

With $L=9/4$ we have $\ell^2\le L^2 T^2$. Including $4\pi$,
the absolute contribution for $m\ge2$ is at most
\[
 \frac{S_T^m(L^2T^2)^{m-1}}{2^{2m-1}(m-1)!m!}.
\]
Its first term is $S_T^2L^2T^2/16$; the ratio of consecutive
terms is at most $1/24$ when $L^2T^2K\le1$.
Summing gives \eqref{eq:born}, with the stated conservative
$C_B$. Nothing in this bound depends on derivatives of $U$,
nor on its sign, nor on whether it varies with $T$.
\end{proof}

\section{Joint polynomial constraint and separation}
\label{sec:proof}
\begin{lemma}[Translated readings determine a quartic polynomial]
\label{lem:rank}
On polynomials of total degree at most four in three variables the
linear map
\[
 (\mathcal LP)_\alpha=
 \tfrac12\int P(\alpha/4+y)\dd\mu_1(y),\qquad |\alpha|\le4
\]
is an isomorphism onto $\R^{35}$. There is a finite constant $B_L>0$
such that $\|P\|_{L^\infty(B_5)}\le B_L\max_\alpha| (\mathcal LP)_\alpha|$.
\end{lemma}
\begin{proof}
Averaging the translation of a polynomial over a measure of mass
one preserves its highest-degree homogeneous part, and in monomial
coordinates differs from the identity by a strictly degree-lowering
map $N$. As $N^5=0$, this averaging is invertible with inverse
$I-N+N^2-N^3+N^4$. Evaluation on the nodes $\alpha/4$ is also
invertible. Indeed the Newton basis
$\prod_i\binom{4a_i}{\beta_i}$, $|\beta|\le4$, has a unit triangular
evaluation matrix when nodes and indices are ordered by total degree:
the entry vanishes unless $\alpha_i\ge\beta_i$ for every $i$, and
on equal total degrees only $\alpha=\beta$ remains.
The factor $1/2$ preserves invertibility.

For a concrete finite constant, in monomial coefficient coordinates
let
\[
L_{\alpha\beta}=\frac12\sum_{\gamma\le\beta}
\binom{\beta}{\gamma}(\alpha/4)^{\beta-\gamma}
\int y^\gamma\dd\mu_1(y).
\]
One may take
$B_L=\sum_\beta 5^{|\beta|}\sum_\alpha|(L^{-1})_{\beta\alpha}|$.
It is fixed once the smears are fixed. No numerical rank
inference is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $B=|A|>0$, and write the largest menu mismatch for a candidate
$U$ as $E=\max_{(a,h)\in\mathcal M}
|R^{\Sch}_{a,h}-R^{\flatmetric}_{a,h}|$.
The actual scaled Taylor polynomial of the \emph{same} potential is
\[
 P_T(y)=\sum_{|\beta|\le4}\frac{\partial^\beta U(0)}{\beta!}T^{|\beta|}y^\beta.
\]
For $T$ small enough that $TB_5\subset\mathcal O$, the cap
\eqref{eq:prior} guarantees
\begin{equation}
 \|U(T\cdot)-P_T\|_{L^\infty(B_5)}\le D_K T^5,
 \qquad D_K=K(5\sqrt3)^5/5! .
 \label{eq:taylor}
\end{equation}
This follows from the one-variable Taylor formula on the segment
$t\mapsto U(tTy)$ and the bound on all fifth partial derivatives;
the same $D_K$ works for adversarial $U_T$. Set
$X_T=\|P_T\|_{L^\infty(B_5)}$. In particular
$S_T\le X_T+D_KT^5$.

Using \eqref{eq:curvread}, \eqref{eq:born} and \eqref{eq:taylor}
in all $35$ unit-scale rows gives
\begin{equation}
 \max_\alpha |(\mathcal LP_T)_\alpha-AT^4|
 \le E+C_0T^5+C_BT^2S_T^2,qquad C_0=C_S+D_K/2 .
 \label{eq:rankbound}
\end{equation}
If $E>BT^4$ we already have a lower bound of the desired order.
Otherwise $E\le BT^4$. Since $S_T\le K$, Lemma~\ref{lem:rank}
and \eqref{eq:rankbound} imply
\[
 X_T\le B_L\bigl(2BT^4+C_0T^5+
 C_BKT^2(X_T+D_KT^5)\bigr).
\]
In fixed units take $T\le1$ and decrease $T_0$ until
$B_L C_BKT^2\le1/2$ (in addition to the previous smallness
conditions). Absorption gives
\begin{align}
 X_T&\le C_1T^4, & C_1&=2B_L(2B+C_0+C_BKD_K),\\
 S_T&\le C_2T^4, & C_2&=C_1+D_K .
\end{align}
This is the decisive bootstrap of the \emph{local} potential.
The actual nonlinear retarded error now obeys
$|e_{a,h}|\le C_BC_2^2T^{10}$.
Apply Lemma~\ref{lem:rank} to $P_T-2AT^4$ in the refined
\eqref{eq:rankbound}; a polynomial equal to the constant $2AT^4$
has all unit-scale rows equal to $AT^4$. Hence
\begin{equation}
 \|P_T-2AT^4\|_{L^\infty(B_5)}
 \le B_L(E+C_3T^5),\qquad C_3=C_0+C_BC_2^2 .
 \label{eq:promote}
\end{equation}
Thus the near-constant leading translated readings constrain the
actual shared scaled jet. They do not posit open-window measurements
of $[v_0]$ or independently adjustable coincidence coefficients.

The second-scale probability $\mu_2$ also lives in $B_5$.
Equations \eqref{eq:born}, \eqref{eq:taylor}, and \eqref{eq:promote}
therefore imply
\[
 |R^{\flatmetric}_{0,2}(U,T)-AT^4|\le (B_L/2)E+C_4T^5,
 \qquad C_4=B_L C_3/2+D_K/2+C_BC_2^2 .
\]
The curved response is $16AT^4+\rho_{0,2}$ by
\eqref{eq:curvread}. The triangle inequality yields
\[
 15BT^4\le(1+B_L/2)E+C_5T^5,qquad C_5=C_4+C_S .
\]
Choose $T_0$ sufficiently small that $C_5T_0\le15B/2$ as well.
All threshold conditions involve only fixed finite constants,
never the competing potential. Combining the two cases proves
the lower bound with
\[
 c_*=\min\{B,(15 B/2)/(1+B_L/2)\}>0.
\]
For the upper bound take the legal $U=0$. Its strictly timelike
flat response is exactly zero, whereas all curved responses
obey \eqref{eq:curvread}. Thus $C_*=16B+C_S$ suffices for
$T\le1$. Taking the infimum proves \eqref{eq:main}; attainment
is not needed. The zero potential also gives the $O(T^4)$ upper
for any fixed finite positive unit-integral family with bounded
rescaled geometry in the same shrinking chart. In particular a
nonshrinking raw response gap cannot hold.
\end{proof}

\section{Exact single-reading alias and precision}\label{sec:alias}
\begin{proposition}[Single reading]
For any one fixed positive normalized strictly timelike probe of
the prescribed shrinking type, if $K>0$ and the prior contains
small signed constant potentials, then for all sufficiently small
$T$ there is a legal constant potential giving exactly the curved
reading.
\end{proposition}
\begin{proof}
For $U=q$ constant let $F_T(q)$ be the actual flat reading, and
let $Y_T$ be the curved one, of order $T^4$. The convergent
series \eqref{eq:volterra}--\eqref{eq:convolution} gives
$F_T(0)=0$, $F'_T(0)=1/2$ and, on any fixed bounded $q$ interval,
\[
 F_T(q)=q/2+O(T^2q^2),\qquad
 F'_T(q)=1/2+O(T^2|q|).
\]
The derivative estimate is obtained by termwise differentiation
of the factorially convergent series. Choose $q_0>0$ sufficiently
small that $[-q_0,q_0]$ is legal. For small $T$ the derivative
is at least $1/4$ throughout this interval, so its image includes
$[-q_0/4,q_0/4]$. Since $Y_T=O(T^4)$ it lies in this image.
The intermediate value theorem and monotonicity give a unique
$q_T$ there with $F_T(q_T)=Y_T$, and $|q_T|\le4|Y_T|$.
Substitution gives $q_T=2Y_T+O(T^{10})$. It has zero spatial
derivatives and obeys the cap. This is equality of the actual
readings, not merely equality of truncated coefficients.
\end{proof}

A finite collection with one reading at each of finitely many
fixed mutually separated centers also need not help: for each
center use a fixed disjoint plateau cutoff and its own constant
alias, whose amplitude is $O(T^4)$. Finite propagation preserves
each alias locally, and the sum has $C^5$ norm tending to zero.
This observation under the signed prior does not contradict
Theorem~\ref{thm:main}, where coalescing centers are coupled by
the uniform jet bound.

In calibrated units, per-reading deterministic absolute errors
$\eta<c_*T^4/2$ give disjoint enlarged hypothesis sets. For example
compare the measured vector to the known curved vector in
sup-norm: if its distance is at most $\eta$, accept the curved
case, otherwise reject in the stated binary comparison.
If only the quartic prediction is used, allocate its
$C_ST^5$ uncertainty separately. Conversely $U=0$ supplies a
common midpoint observation once the error is at least
$C_*T^4/2$. Thus the deterministic precision order is sharp
for this menu. These statements concern errors in response
units, not a free amplification of the signal.

As a conditional sampling statement, suppose each reading
is repeated independently within that setting with zero-mean
additive noise bounded by $b_0$ in absolute value, and a
systematic bias bounded by $c_*T^4/8$. Hoeffding's inequality
and a union bound over 36 settings give the sufficient number
of repetitions per setting
\[
 n\ge\max\left\{1,\left\lceil
 \frac{128b_0^2}{c_*^2T^8}\log\frac{72}{\alpha}
 \right\rceil\right\}
\]
for failure probability at most $\alpha$: the mean noise
is then at most $c_*T^4/8$, so the combined error is at most
$c_*T^4/4$. No stochastic minimax lower bound is asserted.

The principal response units use unit physical $L^1$ norms.
If instead each source and readout is physically $L^2$ normalized
with the same shapes, the two $L^1$ masses have product of
order $(hT)^4$. Dividing both hypotheses by the fixed leading
flat product returns the present calibrated units with the
curved prediction changed by relative $1+O(T)$, hence only
$O(T^5)$ additive error there. The corresponding unrescaled
$L^2$ response gap for this menu is $\Theta(T^8)$, with a
conditional sufficient $T^{-16}$ repeat scale only if bounded
raw-unit noise and shrinking systematic error are stipulated.
This dependence on normalization is part of the resource model,
not a claim that arbitrarily concentrated sources or detectors
can be realized physically.

\section{Time-dependent scalar nuisances: separation and exact failure of the spatial menu}
\label{sec:dyn}

The static assumption in \eqref{eq:prior} is a substantive restriction on
the access problem.  We now allow one common time-dependent scalar
potential, without changing the curved model, the calibrated units, or
the strictly interior nature of the tests.  The original spatial menu
\eqref{eq:menu} is insufficient in this larger class: for every positive
fixed cap its entire curved record is reproducible \emph{exactly} by one
legal nonstationary potential.  Nevertheless, a finite spacetime menu
recovers the sharp fourth-order separation.  The sufficient enlarged
menu extends the polynomial argument of Section~\ref{sec:proof};
the exact loss of the inherited menu requires a separate nonlinear
argument.

\subsection{Spacetime prior and two calibrated menus}
\label{sec:dyn-model}

Retain the point $p$, mass $M>0$, radius $r>2M$, $f=1-2M/r$,
and the chart of Section~\ref{sec:model}.  Write $x=(\tau,X)$, with
$x(p)=0$ and $g(p)=\eta$.  Here $\tau$ is the rescaled static time,
not an assertion of a globally inertial chart.  The flat comparator
is inertial in the corresponding coordinates.  We retain $V$ for
the smooth Hadamard tail in \eqref{eq:had}, and use $U$ for the
flat potential, now depending on all four coordinates:
\begin{equation}
 P_U=\Box_\eta-U(\tau,X),\qquad
 U\in C^\infty(\mathcal O_4;\R),\qquad
 \norm{U}_{C^5(\mathcal O_4)}
 :=\max_{|\beta|\le5}\sup_{x\in\mathcal O_4}
       \abs{\partial^\beta U(x)}\le K .
 \label{eq:dyn-prior}
\end{equation}
The multiindex is now four-dimensional, $\mathcal O_4$ is a fixed
open spacetime neighborhood of $p$ in the chart, and $K\ge0$ is fixed.
Outside the local causal support a smooth bounded extension agreeing
there may be used to define the flat retarded inverse, with no effect
on any measured pairing.  The same real, possibly signed $U$ must
serve all settings.  It may be chosen anew for each $T>0$.

Let $e_0=(1,0,0,0)$ and retain the fixed identical bump $b$,
nonnegative, smooth, of coordinate integral one, with support in the
Euclidean four-ball of radius $\epsilon=1/16$, as in
\eqref{eq:bump}.  For a spacetime translation $a\in\R^4$ and
$h\in\{1,2\}$ set
\begin{equation}
 c_-=Ta,\qquad c_+=T(a+he_0).
 \label{eq:dyn-centers}
\end{equation}
Use exactly \eqref{eq:bump} at these centers, with exact volume mass
$Z^g_{c,h,T}$ for each curved source and readout and $Z^\eta=1$ in
flat space.  The response is still \eqref{eq:reading}:
the invariant fundamental solution satisfies
$P G_{\rm ret}=-\delta_g$, and the two endpoint tests have unit physical
$L^1$ mass.  No gain is adjusted using the data.  The original menu
\eqref{eq:menu} embeds in this notation by taking the time component
of every $a$ to be zero.

Define the spacetime scale menu
\begin{equation}
 \mathcal M_{\mathrm{spacetime}}
 =\{(\alpha/4,1):\alpha\in\mathbb N_0^4,\ |\alpha|\le4\}
       \ \cup\ \{(0,2)\}.
 \label{eq:dyn-menu}
\end{equation}
There are $\binom{8}{4}=70$ unit-scale settings and one extra setting.
A second menu, denoted $\mathcal M_{\mathrm{boost}}$, retains exactly
these 70 unit-scale settings and replaces the scale-two setting by
one centered unit-scale pair transformed in its entirety by the
radial Lorentz boost $\Lambda$ of velocity $v=1/4$ in the central
$(\tau,X_1)$ plane.  For this menu choose the radially symmetric
four-dimensional $b$ given as an example in Section~\ref{sec:model}.
The boosted centers are $0,T\Lambda e_0$, with profile proportional to
$T^{-4} b(\Lambda^{-1}(x-c)/T)$ at each center.  In flat space
$\det\Lambda=1$, and in the curved model each profile is divided by
its exact physical volume mass.  The center separations of the
unboosted and boosted unit rows have the same central Minkowski
proper length $T$; no exact equality of all off-center clock intervals
at finite $T$ is posited.

All choices are made before responses are known.  For an unboosted
row any endpoint pair obeys
\[
 \frac{7hT}{8}\le\tau-\tau'\le\frac{9hT}{8},
 \qquad |X-X'|\le\frac{hT}{8}.
\]
Thus straight chart segments are strictly future timelike with a
uniform rescaled flat margin.  The fixed boost takes the compact
set of unit-scale directions into another compact strictly future
timelike set.  These margins persist for small $T$ by smoothness of
$g$ at $p$.  Since there are finitely many bounded rescaled
translations and shapes, all endpoint supports are in a fixed
causally convex normal neighborhood for sufficiently small $T$.
There the direct term in \eqref{eq:had} is absent on every endpoint
product support, and the measured response is the physical average
of the smooth $V$ alone.

Choose a fixed $R>0$ large enough that $TB_R$, where
$B_R=\{z\in\R^4:|z|\le R\}$ is a Euclidean ball, contains the endpoint
supports and all relevant flat causal intervals for both menus and
the original menu.  Indeed the spatial displacement of an
intermediate point from the earlier endpoint is at most its elapsed
time, and its time lies between those of the endpoints.  All
rescaled quantities involved are bounded; for instance $R=10$
suffices here.  Decrease $T$ so that $TB_R\subset\mathcal O_4$ and
all such supports lie in the fixed local comparison region.  A
common finite bound $D$ on the dimensionless flat endpoint time
differences exists for these menus.

\begin{theorem}[Sharp separation against a spacetime scalar potential]
\label{thm:dyn-separation}
Under \eqref{eq:dyn-prior}, for each fixed $K\ge0$ and for
$\mathcal N=\mathcal M_{\mathrm{spacetime}}$ of
\eqref{eq:dyn-menu}, there are $c_*,C_*,T_0>0$ such that
\begin{equation}
 c_*T^4\le
 \inf_{U\ \mathrm{legal}}\max_{j\in\mathcal N}
 \abs{R^{\Sch}_j(T)-R^{\flatmetric}_j(U,T)}
 \le C_*T^4,\qquad 0<T\le T_0 .
 \label{eq:dyn-main}
\end{equation}
The same statement holds separately for
$\mathcal N=\mathcal M_{\mathrm{boost}}$ with the stated symmetric
profile.  The constants may depend on the fixed center, calibrated
chart, profile, neighborhood and cap, but not on the competing
potential.
\end{theorem}

\begin{theorem}[Exact failure of the inherited 36-setting menu]
\label{thm:dyn-oldalias}
Fix the actual spatial menu $\mathcal M$ in \eqref{eq:menu},
with any of its allowed identical profiles $b$.  For every fixed
$K>0$ and all sufficiently small $T>0$ there is one real smooth
time-dependent $U_T$ satisfying \eqref{eq:dyn-prior} for which
\begin{equation}
 R^{\flatmetric}_{a,h}(U_T,T)=R^{\Sch}_{a,h}(T)
       \quad\text{for every }(a,h)\in\mathcal M .
 \label{eq:dyn-exact}
\end{equation}
In fact the potentials can be constructed with a fixed smooth
compact cutoff such that
\begin{equation}
 \norm{U_T}_{C^5(\mathcal O_4)}=O(T)\longrightarrow0 .
 \label{eq:dyn-physicalnorm}
\end{equation}
Consequently the infimum of the inherited menu's largest response
mismatch is exactly zero and attained.  When $K=0$ instead, that
infimum is $\Theta(T^4)$.
\end{theorem}

\subsection{Curved responses in the physical units}
\label{sec:dyn-curved}

We use the established coefficient \eqref{eq:quartic} from
Section~\ref{sec:curv}, in the same normalization, not an individual
coincidence coefficient.  In particular the corrected
Anderson--Hu table already includes both errata
\cite{andersonhu,aherr1,aherr2}; its tail coefficient must be divided
by two once in convention \eqref{eq:had}.  The proper-at-$p$
coordinate conversion and the independent time-axis check in
Section~\ref{sec:curv} give
\[
 H=-\frac{3M^2 f}{2240r^8}<0,\qquad
 Q_4(d,u,w)=H\bigl(5d^4+18d^2w^2-6d^2u^2
                       +3w^4-6u^2w^2+u^4\bigr),
\]
where $d=\tau-\tau'$, $u=X_1-X'_1$ and
$w^2=(X_2-X'_2)^2+(X_3-X'_3)^2$.
For the polynomial $Q_4/H$, its second $d$ derivative and the
three-dimensional spatial Laplacian both equal
$60d^2+36w^2-12u^2$; thus $\Box_\eta Q_4=0$.
The lower separation orders of the full tail cancel in the vacuum
patch, consistently with the covariant coefficients
\cite{owgeo,ownongeo}.  Taylor expansion of the smooth tail about the
variable unprimed endpoint through degree four, with bounded fifth
derivatives on a fixed smaller chart neighborhood, gives
$V_{\Sch}(q,q')=Q_4(q-q')+O(T^5)$ uniformly on these bounded rescaled
supports.  Freezing the smoothly varying fourth coefficient at $p$
also costs only $O(T^5)$.  This is a finite-order estimate.

The volume normalization in \eqref{eq:bump} remains necessary for
temporal translations and for the boosted shapes.  In the fixed
chart, $j_g(p)=1$ and for all these supports $|j_g-1|\le c_jT$.
Changing variables to each rescaled bump, its physical probability
density is $b(z)j_g(x(z))/Z^g$ (also for the boost, of determinant
one).  Since $|Z^g-1|\le c_jT$, the ratio $j_g/Z^g$ differs uniformly
from one by at most $4c_jT$ for $c_jT\le1/2$.  Hence the product
physical endpoint measure changes the leading fourth-order
average by $O(T^5)$.  The lower-order direct term remains exactly
absent, not merely small.

Let $A$ be the same unit-scale quartic average as in
Section~\ref{sec:curv}, i.e. the average of $Q_4$ on the
dimensionless flat endpoint difference of the centered unit pair.
Homogeneity and common translation of the endpoints give
\begin{equation}
 R^{\Sch}_{a,h}(T)=h^4 A T^4+\rho_{a,h}(T),\qquad
 |\rho_{a,h}(T)|\le C_S T^5
 \label{eq:dyn-curved}
\end{equation}
for every unboosted row, uniformly on the finite menu.  On the unit
pair's support the bracket of $Q_4/H$ is at least
$5(7/8)^4-6(9/8)^2(1/8)^2-6(1/8)^4=11513/4096>0$.
Thus $A<0$ and $|A|\ge11513|H|/4096$, independently of any
special symmetry of $b$.  In the boosted unit row the identical
argument with transformed endpoint differences gives
\begin{equation}
 R^{\Sch}_{\Lambda}(T)=A_\Lambda T^4+O(T^5),\qquad
 A_\Lambda=\mathbb E_b Q_4(\Lambda\Delta),
 \label{eq:dyn-boostcurved}
\end{equation}
where $\Delta=(d,u,X_2-X'_2,X_3-X'_3)$ is the dimensionless
unboosted random endpoint difference and $\mathbb E_b$ denotes
averaging over the two flat unit bumps.  All constants here involve
only the fixed curved geometry and calibrated shapes, never the
potential.  A fixed smooth normal chart with the same first
differential would preserve the leading quartic (differences
change by $O(T^2)$), but the exact failure assertion concerns the
literal inherited menu in its specified chart.

\subsection{Actual retarded expansion and a spacetime Born measure}
\label{sec:dyn-born}

\begin{lemma}[Uniform time-dependent retarded remainder]
\label{lem:dyn-born}
For the stated finite menus there are fixed probability measures
$\mu_j$ on $B_R$ such that
\begin{equation}
 R^{\flatmetric}_j(U,T)
     =\tfrac12\int U(Tz)\dd\mu_j(z)+e_j(U,T),\qquad
 |e_j(U,T)|\le C_B T^2 S_T^2 ,
 \label{eq:dyn-born}
\end{equation}
where $S_T=\sup_{z\in B_R}|U(Tz)|$ and one can take $C_B=D^2/8$
when $D^2T^2 S_T\le1$.  In particular the estimate holds uniformly
under \eqref{eq:dyn-prior} for all sufficiently small $T$.
For a unit translated row $\mu_j$ is the translate by $a$ of the
centered $\mu_1$; for scale $h$ the centered law is its pushforward
by $z\mapsto hz$.  In the original centered unit row its temporal
first moment is
\begin{equation}
 m_b=\int z^0\dd\mu_1(z)
     =\tfrac12+\int z^0 b(z)\dd^4z\in[7/16,9/16] .
 \label{eq:dyn-meantime}
\end{equation}
For two real smooth potentials locally bounded by $S$ on $TB_R$,
writing $\delta=\sup_{z\in B_R}|U(Tz)-\widetilde U(Tz)|$, the
nonlinear remainder satisfies
\begin{equation}
 |e_j(U,T)-e_j(\widetilde U,T)|
       \le (D^2/4)T^2 S\delta
       \quad(D^2T^2S\le1).
 \label{eq:dyn-born-lip}
\end{equation}
Neither potential needs to be time independent.
\end{lemma}

\begin{proof}
Write $L=\partial_\tau^2-\Delta_X$, so that
$P_U=-(L+U)$ and $(L+U)G_U=\delta$.  The free retarded
kernel is $G_0(\tau,X)=\delta(\tau-|X|)/(4\pi|X|)$.
Take a smooth bounded extension of $U$ agreeing on a neighborhood
of the relevant causal intervals; finite speed of propagation
makes each measured pairing independent of that extension.
On a finite time slab, multiplication by $U(s,\cdot)$ is bounded
on spatial $L^2$ at each time $s$.  The free sine propagator
$\sin((\tau-s)|D_X|)/|D_X|$ has operator norm at most $\tau-s$
for $\tau\ge s$.  Thus the time-ordered iteration of $G_0U$ is
majorized by the repeated convolution of the scalar function
$\tau\mapsto\tau\,\mathbf 1_{\tau\ge0}$ and the time-uniform
sup norm of the extension.  On a slab of length $L_{\rm slab}$,
the integrated norm of the $m$th iteration is at most
$\norm{U}_\infty^m L_{\rm slab}^{2m}/(2m)!$.
Young's inequality gives this bound also on slab $L^2$.
It follows that the same expression as \eqref{eq:volterra},
\begin{equation}
 G_U=\sum_{m\ge0}(-1)^m G_0(UG_0)^m ,
 \label{eq:dyn-volterra}
\end{equation}
converges in operator norm.  The series solves the causal integral
equation with zero past data, and uniqueness of the retarded
hyperbolic solution identifies it with the actual inverse.
There is no time-translation assumption on the multiplication
operator, no spectral positivity requirement on $U$, and no
smallness assumption needed for this convergence.  The smallness
conditions below are only for convenient local bounds.

For clarity, the positive majorizing convolutions are precisely
\eqref{eq:convolution}.  Their first interior value is obtained
in the rest frame of two distinct timelike endpoints separated by
proper time $\ell>0$: the cone equations force the intermediate
time and radius to be $\ell/2$.  The radial product of the two
cone factors has angular integral $4\pi/(16\pi^2)$ and the
remaining radial delta contributes $1/2$, giving $1/(8\pi)$.
Lorentz invariance gives the same interior value for every
timelike pair.  Distributionally,
$L\theta(\tau-|X|)=2\delta(\tau-|X|)/|X|$, and for $k\ge1$,
\[
 L\bigl[\theta(\tau-|X|)(\tau^2-|X|^2)^k\bigr]
 =4k(k+1)\theta(\tau-|X|)(\tau^2-|X|^2)^{k-1}.
\]
There is no additional cone term for $k\ge1$: the polynomial
vanishes on the characteristic boundary and contraction with
the cone normal gives zero there.  The flux from an excised
small tip tends to zero (these powers are locally integrable).
Retarded uniqueness therefore gives the recurrence with the
correct normalization
\[
 G_0^{*(m+1)}(\tau,X)=
 \frac{\theta(\tau-|X|)(\tau^2-|X|^2)^{m-1}}
      {4\pi\,2^{2m-1}(m-1)!m!},\qquad m\ge1 .
\]
In particular, for each strictly future timelike endpoint pair
the one-insertion measure
$8\pi G_0(q-z)G_0(z-q')\dd^4z$ is well defined
(the two cones meet transversely) and has total mass one.
In the rest frame it is the normalized angular law on the
sphere at the temporal midpoint, centered spatially at the
midpoint.  Consequently its full spacetime first moment,
after affine Lorentz transformation back to the given inertial
chart, is $(q+q')/2$.

Average this law with the two positive flat physical unit
endpoint measures, then push it forward under $z\mapsto z/T$.
This gives the probability $\mu_j$ in \emph{spacetime}, not
just the spatial marginal used in Lemma~\ref{lem:flat}.
It is supported on $B_R$.  Common endpoint translations
translate the measure; the free kernel scales with degree $-2$
so the two kernel factors and insertion volume cancel under
dilation, giving the stated pushforward law.  Averaging the
endpoint midpoint identity at scale $h$ gives temporal
first moment $hm_b$ in a centered row, with $m_b$ in
\eqref{eq:dyn-meantime}.  A spatial translation does not change
this moment; in particular for radial $b$, $m_b=1/2$.

On all our supports the free term is exactly zero.  The
$m=1$ minus sign in \eqref{eq:dyn-volterra} cancels the
$-4\pi$ response sign in \eqref{eq:reading}; the result is
the first term of \eqref{eq:dyn-born} with factor $1/2$.
All intermediate insertions in every retarded chain lie in the
causal interval of its endpoints.  Dominate the absolute value
of the $m$th term by $S_T^m$ times the positive free convolution
above, paired with the positive endpoint tests.  This uses
iterated causal measures, not a product of singular distributions
at coincident external endpoints.  On the strictly timelike
product supports the majorant is an ordinary bounded density.
Since the physical flat endpoint masses are one and their
time differences are at most $DT$, the $m$-insertion response
magnitude for $m\ge1$ is at most
\begin{equation}
 a_m=\frac{S_T^m(D^2T^2)^{m-1}}
              {2^{2m-1}(m-1)!m!}.
 \label{eq:dyn-majorant}
\end{equation}
The smeared sum is absolutely convergent and agrees with the
actual pairing by the operator convergence of
\eqref{eq:dyn-volterra}.  Starting at $m=2$, the first term
is $S_T^2 D^2T^2/16$.  For $m\ge2$, the ratio of consecutive
terms is $D^2T^2S_T/[4m(m+1)]\le1/24$ under the smallness
condition in the lemma.  Summation yields \eqref{eq:dyn-born}.

For the difference of two remainders telescope the ordered
$m$-fold product of potential factors.  The new majorant is
\eqref{eq:dyn-majorant} with $S_T^m$ replaced by
$m S^{m-1}\delta$.  Its consecutive ratio for $m\ge2$ is at
most $D^2T^2S/(4m^2)\le1/16$; its first term is
$D^2T^2 S\delta/8$.  Summing proves \eqref{eq:dyn-born-lip}.
All bounds refer only to the local potential magnitude on the
relevant shrinking support, not to its magnitude on a larger
slab.  They hold for either sign and for each member of any
adversarial $T$-dependent sequence.
\end{proof}

The time dependence is not captured by merely reusing the static
spatial probability.  For example, the flat transport equations
still give
$v_0(x'+z,x')=\tfrac12\int_0^1 U(x'+\lambda z)\dd\lambda$,
but now $4[v_1]=-[P_Uv_0]$ implies
$[v_1]=U^2/8-\Box_\eta U/24$, with
$\Box_\eta=-\partial_\tau^2+\Delta_X$.  The actual Born law in
Lemma~\ref{lem:dyn-born} includes the temporal variation in the
whole interior tail.

\subsection{Shared spacetime jet and the scale separation}
\label{sec:dyn-jet}

\begin{lemma}[Seventy translated readings constrain the quartic jet]
\label{lem:dyn-rank}
On the real space $\mathcal P_4(\R^4)$ of polynomials of total
degree at most four, the map
\begin{equation}
 (\mathcal L_4 P)_\alpha
 =\tfrac12\int P(\alpha/4+z)\dd\mu_1(z),
 \qquad |\alpha|\le4 ,
 \label{eq:dyn-rank}
\end{equation}
is an isomorphism onto $\R^{70}$.  In particular there is a fixed
$B_4<\infty$ such that
$\norm{P}_{L^\infty(B_R)}\le B_4\norm{\mathcal L_4P}_\infty$.
\end{lemma}

\begin{proof}
For each multiindex $\beta$, take the Newton basis polynomial
$\prod_{i=0}^3\binom{4a_i}{\beta_i}$ with the indices ordered
by increasing total degree (and the same ordering of ties in
the rows and columns).  Translation averaging against
$\mu_1$ preserves the highest homogeneous part of any polynomial
and adds only lower-degree terms.  Thus its matrix in this basis
is triangular with diagonal one.  Evaluation at $\alpha/4$ is
unit lower triangular since its entry vanishes unless
$\alpha_i\ge\beta_i$ for every $i$, and for equal total degrees
this means $\alpha=\beta$.  Including the factor $1/2$ in
each row gives determinant $2^{-70}$ in these coordinates.
This is exact for the actual moment law, not a dimension
count or numerical rank claim.  Finite-dimensional norm
equivalence supplies $B_4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dyn-separation} for the scale menu]
For an arbitrary legal $U$ let
\[
 P_T(z)=\sum_{|\beta|\le4}
       \frac{T^{|\beta|}\partial^\beta U(0)}{\beta!}z^\beta
\]
be its actual scaled spacetime Taylor polynomial.  Taylor along
the segment from $0$ to $Tz$ inside $\mathcal O_4$ gives the uniform
bound
\begin{equation}
 \norm{U(T\cdot)-P_T}_{L^\infty(B_R)}
 \le D_K T^5,\qquad D_K=K(2R)^5/5! .
 \label{eq:dyn-taylor}
\end{equation}
Indeed the fifth derivative along that segment is at most
$KT^5(\sum_{i=0}^3|z_i|)^5\le KT^5(2R)^5$.  The integral
remainder gives the factorial; no derivatives of order six
or analyticity assumptions enter.

Set $B=|A|>0$, $X_T=\norm{P_T}_{L^\infty(B_R)}$ and
let $E=\max_j|R^{\Sch}_j-R^{\flatmetric}_j|$ for the chosen
candidate across the menu.  From the 70 unit rows,
\eqref{eq:dyn-curved}, \eqref{eq:dyn-born} and \eqref{eq:dyn-taylor}
give
\begin{equation}
 \norm{\mathcal L_4P_T-AT^4\mathbf 1}_\infty
 \le E+C_0T^5+C_BT^2 S_T^2,\qquad C_0=C_S+D_K/2 .
 \label{eq:dyn-bootstrap}
\end{equation}
Here $S_T\le K$ and $S_T\le X_T+D_KT^5$.  If $E>BT^4$ the
required lower bound already holds.  Otherwise
$E\le BT^4$ and Lemma~\ref{lem:dyn-rank} yields
\[
 X_T\le B_4\bigl[2BT^4+C_0T^5+
                  C_BKT^2(X_T+D_KT^5)\bigr].
\]
Choose $T\le1$ in fixed units and $B_4 C_B K T^2\le1/2$.
Absorbing the $X_T$ term shows that $X_T\le C_1T^4$ and
$S_T\le C_2T^4$, with fixed finite constants.
Thus the actual nonlinear remainder in every row is
$O(T^{10})$, not an $O(T^2K^2)$ error that would swamp the
signal.  Reapply the inverse bound to
$P_T-2AT^4$, whose image subtracts $AT^4\mathbf 1$, to obtain
\begin{equation}
 \norm{P_T-2AT^4}_{L^\infty(B_R)}
     \le B_4(E+C_3T^5).
 \label{eq:dyn-constant}
\end{equation}
For any extra fixed row whose insertion law lies in $B_R$,
\eqref{eq:dyn-born} and \eqref{eq:dyn-taylor} now imply
\begin{equation}
 |R^{\flatmetric}_j(U,T)-AT^4|
    \le (B_4/2) E+C_4T^5 .
 \label{eq:dyn-extra}
\end{equation}
The same $B_4$ works regardless of the new row's particular
probability law.

For the extra scale-two row the curved target is $16AT^4+O(T^5)$.
The triangle inequality and \eqref{eq:dyn-extra} give
\[
 15BT^4\le(1+B_4/2)E+C_5T^5 .
\]
Decrease $T_0$ such that $C_5 T_0\le15B/2$.  Combining both cases
for $E$ proves the uniform lower bound in \eqref{eq:dyn-main},
for instance with
$c_*=\min\{B,(15B/2)/(1+B_4/2)\}>0$.
The legal zero potential has exactly zero flat response in
all strictly interior rows.  Equation~\eqref{eq:dyn-curved}
therefore gives the matching $O(T^4)$ upper bound.
Nothing in the argument depends on whether the legal potential
is chosen as a function of $T$.  It also applies to $K=0$,
without division by $K$.  Taking the infimum gives the result.
\end{proof}

\subsection{A second timelike orientation at the same leading scale}
\label{sec:dyn-boost}

\begin{proof}[Proof of Theorem~\ref{thm:dyn-separation} for the boost menu]
Retain the same symmetric $b$ in the 70 unit translated rows
and add the boosted centered pair specified in
Section~\ref{sec:dyn-model}.  In the dimensionless difference
variables put $s=d^2-u^2$.  An algebraic rearrangement gives
\[
 Q_4/H=5s^2+4su^2+18sw^2+12u^2w^2+3w^4 .
\]
Under the radial boost,
$s$ and $w^2$ are invariant, whereas $u'=\gamma(u+vd)$,
$\gamma=(1-v^2)^{-1/2}$.  Because the original profile is
reflection symmetric in the radial coordinate,
$\mathbb E_b[(4s+12w^2)ud]=0$.  Using
$\gamma^2-1=\gamma^2v^2$, the difference of the physical leading
quartic averages in \eqref{eq:dyn-curved} and
\eqref{eq:dyn-boostcurved} is therefore
\begin{equation}
 A_\Lambda-A
   =H\gamma^2v^2\,\mathbb E_b[(4s+12w^2)(u^2+d^2)] .
 \label{eq:dyn-boostgap}
\end{equation}
On the unboosted support, $s\ge3/4$, $d^2\ge49/64$ and
$\gamma^2v^2=1/15$; hence
$|A_\Lambda-A|\ge |H|(1/15)3(49/64)=49|H|/320>0$.
No cancellation of this difference is possible by normalization,
whose effect on the curved leading average is only $O(T^5)$.

The constraint from the same 70 unit rows is unchanged:
\eqref{eq:dyn-constant} and \eqref{eq:dyn-extra} hold if
$E\le BT^4$, with constants chosen for the new menu.  Applying
\eqref{eq:dyn-extra} to the boosted setting and using
\eqref{eq:dyn-boostcurved} yields
\[
 |A_\Lambda-A|T^4\le(1+B_4/2)E+C_6T^5 .
\]
For sufficiently small $T$ this gives the positive lower constant
$\min\{B,|A_\Lambda-A|/[2(1+B_4/2)]\}$, including the case
$E>BT^4$.  The zero potential again gives $O(T^4)$.
The new setting is a prescribed positive physical source and
readout, not an adjustable retarded weight or a null arrival.
\end{proof}

As a check of \eqref{eq:dyn-boostgap} for the radial
four-dimensional $b$, write the centered endpoint difference
as $e_0+\xi$ with $\xi$ the difference of two independent draws
from $b$.  Its law is Euclidean $O(4)$ invariant.  Put
$m_2=\mathbb E_b\xi_i^2$ and
$m_4=\mathbb E_b\xi_i^2\xi_j^2$ for $i\ne j$.
Odd-coordinate moments vanish and
$\mathbb E_b\xi_i^4=3m_4$ by rotational symmetry.
Expanding the quartic and the boost difference gives
\[
 \frac{A}{H}=5+60m_2+60m_4,\qquad
 \frac{A_\Lambda-A}{H}=\frac4{15}
                         +\frac{16}{5}(m_2+m_4).
\]
These identities use the moments of the chosen actual profile;
they require no numerical approximation to them.

\subsection{Exact nonlinear alias of the original settings}
\label{sec:dyn-alias}

\begin{proof}[Proof of Theorem~\ref{thm:dyn-oldalias}]
The target is the actual vector of all 36 normalized curved
pairings of \eqref{eq:menu}, including the exact volume
normalizations.  Write
\[
 y_T=T^{-4}\bigl(R^{\Sch}_j(T)\bigr)_{j\in\mathcal M},
 \qquad y_T=y_0+O(T),\qquad
 y_0=(A\mathbf 1_{35},16A),
\]
by \eqref{eq:dyn-curved}.  The argument below does not replace
$y_T$ by its leading approximation.

\paragraph{Exact first-moment map.}
Use dimensionless coordinates $(s,y)=(\tau/T,X/T)$ and the
36-dimensional real polynomial subspace
\[
 \mathcal W=\{P(s,y)=p(y)+b_1s:
                       p\in\mathcal P_4(\R^3),\ b_1\in\R\}.
\]
The first-Born linear map $\mathcal L_{\rm old}$ on $\mathcal W$
is defined by integrating $P$ against the 36 actual spacetime
probabilities in Lemma~\ref{lem:dyn-born}, with factor $1/2$
in each row.  Use the spatial Newton basis
$\prod_{i=1}^3\binom{4y_i}{\beta_i}$ ordered by degree,
then the basis element $s$ last; order the first 35 rows as
in Lemma~\ref{lem:dyn-rank} and the extra scale-two row last.
The spatial block in this basis, $M_1$, has determinant
$2^{-35}$ by the same averaging and evaluation triangularity
in three variables (or Lemma~\ref{lem:rank} with this basis).
If $\ell_2$ is the spatial functional in the final row, then
\[
 \mathcal L_{\rm old}=
 \begin{pmatrix}
 M_1 & (m_b/2)\mathbf 1_{35}\\
 \ell_2 & m_b
 \end{pmatrix}.
\]
Indeed the temporal first moment is $m_b$ for every unit
spatial translate and $2m_b$ for the final row, by
\eqref{eq:dyn-meantime} and exact dilation of the law.
The first column is $1/2$ in all rows, since it is the
constant basis element.  Subtract $m_b$ times this first
column from the last column.  Its first 35 components
become zero and the last becomes $m_b/2$.  Consequently,
in these specified bases,
\begin{equation}
 \det\mathcal L_{\rm old}
       =\frac{m_b}{2^{36}}\ne0 .
 \label{eq:dyn-olddet}
\end{equation}
In particular, the exact inverse of the limiting target has
the simple form
\begin{equation}
 P_0:=\mathcal L_{\rm old}^{-1}y_0
       =-28A+\frac{30A}{m_b}s .
 \label{eq:dyn-oldleading}
\end{equation}
The first 35 rows evaluate to $(-28A+30A)/2=A$
and the last to $(-28A+60A)/2=16A$.  By invertibility this
is the unique solution for the linear limit.  For the
symmetric profile $m_b=1/2$.  No positive-degree spatial
monomial occurs in $P_0$; this fact, not rank alone, will
ensure legality on a fixed physical neighborhood.

\paragraph{Continuation for the actual retarded map.}
Take a single real $\chi\in C_c^\infty(\mathcal O_4)$ equal
to one on a fixed ball about $p$.  For small $T$, all the
relevant flat causal intervals are in this plateau.
Let $\norm{\cdot}_{\mathcal W}$ be a fixed coefficient norm
on $\mathcal W$ and for $P\in\mathcal W$ define
\begin{equation}
 U_{T,P}(\tau,X)=\chi(\tau,X)T^4P(\tau/T,X/T).
 \label{eq:dyn-cutoff}
\end{equation}
This smooth compactly supported potential is common to the
entire menu.  The scaled local magnitude is bounded by
$C_P T^4\norm{P}_{\mathcal W}$, with fixed $C_P$ by
finite-dimensional norm equivalence on $B_R$.
In the plateau the first-Born response divided by $T^4$
is exactly $\mathcal L_{\rm old}P$.  Define the \emph{actual}
scaled record map by
\begin{equation}
 F_T(P):=T^{-4}\bigl(R^{\flatmetric}_j(U_{T,P},T)\bigr)_{j\in\mathcal M}
          =\mathcal L_{\rm old}P+N_T(P).
 \label{eq:dyn-oldmap}
\end{equation}

On any fixed coefficient ball $\norm{P}_{\mathcal W}\le L_0$,
the local remainder estimates of Lemma~\ref{lem:dyn-born} apply
even before verifying the final physical $C^5$ prior:
each tentative $U_{T,P}$ is a smooth bounded potential,
and on the relevant causal support $S_T=O(T^4)$.
In particular $D^2T^2S_T=O(T^6)\le1$ uniformly on the ball.
Equations~\eqref{eq:dyn-born} and \eqref{eq:dyn-born-lip},
divided by $T^4$, give
\begin{align}
 \norm{N_T(P)}_\infty
   &\le C_B C_P^2 T^6\norm{P}_{\mathcal W}^2,
          \label{eq:dyn-oldnl}\\
 \norm{N_T(P)-N_T(P')}_\infty
   &\le (D^2/4)C_P^2 L_0 T^6\norm{P-P'}_{\mathcal W}
          \qquad (\norm{P}_{\mathcal W},\norm{P'}_{\mathcal W}\le L_0).
          \label{eq:dyn-oldlip}
\end{align}
Each scaled term with $m\ge2$ insertions has factor
$T^{4m+2(m-1)-4}=T^{6(m-1)}$.
Each term is a homogeneous polynomial of degree $m$ in the
coefficients of $P$, so its differential is bounded by the
same telescoped majorant with $m S^{m-1}\delta$ used in
\eqref{eq:dyn-born-lip}.  The factorial bounds
\eqref{eq:dyn-majorant} give uniform convergence of the
series and its first derivatives on every fixed coefficient
ball for sufficiently small $T$ (or on a slightly larger
ball to include its boundary).  Thus, with the corresponding
operator norm,
\begin{equation}
 \sup_{\norm{P}_{\mathcal W}\le L_0}
     \norm{D_P N_T(P)}_{\mathcal W\to\ell^\infty}
        =O(T^6).
 \label{eq:dyn-oldderivative}
\end{equation}
In the raw response the first nonlinear contribution is
$O(T^{10})$; the $O(T^6)$ statements concern the record
divided by $T^4$.  They hold for the untruncated retarded
operator, not merely its first or second Born approximation.

In the closed ball $\norm{P-P_0}_{\mathcal W}\le1$ choose
$L_0\ge\norm{P_0}_{\mathcal W}+1$ and consider
\begin{equation}
 P\longmapsto\Psi_T(P)
    :=\mathcal L_{\rm old}^{-1}(y_T-N_T(P)).
 \label{eq:dyn-contraction}
\end{equation}
The distance of $\Psi_T(P)$ from $P_0$ is bounded by
$\norm{\mathcal L_{\rm old}^{-1}}(C_yT+C_NT^6)$,
using the actual $y_T-y_0=O(T)$ and \eqref{eq:dyn-oldnl}.
Its Lipschitz constant is at most
$\norm{\mathcal L_{\rm old}^{-1}} C_{L_0}T^6$ by
\eqref{eq:dyn-oldlip}.  Both bounds are less than $1/2$ for
sufficiently small $T$.  Banach's contraction theorem gives
a fixed point $P_T$ in this complete coefficient ball,
with
\begin{equation}
 F_T(P_T)=y_T,\qquad
 \norm{P_T-P_0}_{\mathcal W}=O(T).
 \label{eq:dyn-fixedpoint}
\end{equation}
Thus \eqref{eq:dyn-exact} holds exactly with $U_T=U_{T,P_T}$;
the only target approximation used was to control the ball
for the contraction, not to change the target.

\paragraph{Unscaled physical legality.}
It remains to show that this inverse construction does not
hide a violation of the fixed physical derivative cap.
Expand $P_T$ as
\[
 P_T(s,y)=a_0(T)+b_1(T)s+
          \sum_{1\le|\beta|\le4}a_\beta(T)y^\beta .
\]
By \eqref{eq:dyn-oldleading} and \eqref{eq:dyn-fixedpoint},
\[
 a_0(T)=-28A+O(T),\qquad b_1(T)=30A/m_b+O(T),\qquad
 a_\beta(T)=O(T)\quad(1\le|\beta|\le4).
\]
The physical potential is therefore
\begin{equation}
 U_T(\tau,X)=\chi(\tau,X)
  \left[T^4a_0(T)+T^3b_1(T)\tau+
     \sum_{1\le|\beta|\le4}T^{4-|\beta|}a_\beta(T)X^\beta\right].
 \label{eq:dyn-unscaled}
\end{equation}
For each fixed monomial, the product with the fixed cutoff
has finite $C^5$ norm on $\mathcal O_4$, independent of $T$,
by the Leibniz rule on a fixed compact support (including
all mixed time and space derivatives).  The unscaled
coefficients are respectively $O(T^4)$, $O(T^3)$ and
$O(T^{5-k})$ for $k=|\beta|\in\{1,2,3,4\}$.  The worst
power is $T$ for degree four.  Outside the support every
derivative vanishes.  Thus there is a fixed $C_{\rm phys}$
with $\norm{U_T}_{C^5(\mathcal O_4)}\le C_{\rm phys}T$,
proving \eqref{eq:dyn-physicalnorm}.  The cutoff is not
scaled with $T$.  On the plateau at $p$ one has
$\partial_\tau U_T(p)=T^3(30A/m_b+O(T))\ne0$ for sufficiently
small $T$; the alias is genuinely nonstationary.

For every fixed $K>0$ choose $T$ sufficiently small to
satisfy both the preceding conditions and
$C_{\rm phys}T\le K$.  Then $U_T$ obeys the prior, and the
infimum of the nonnegative sup mismatch is attained at zero.
The threshold may depend on $K$; this is not a uniform claim
for arbitrary simultaneous $K=K(T)\to0$.
When $K=0$, the zeroth-order part of \eqref{eq:dyn-prior}
forces $U=0$ throughout $\mathcal O_4$, and extensions
outside cannot affect the local pairings.  Every flat
response is zero, whereas \eqref{eq:dyn-curved} has $A\ne0$.
The gap is then $\Theta(T^4)$.  This completes the proof.
\end{proof}

The exact alias concerns the literal 36 settings, not just a
failure of their earlier static proof or a leading-order match.
It does not contradict Theorem~\ref{thm:main}, whose comparator
is static.  The enlarged menus recover the same sharp exponent
within the larger bounded-jet class; their construction is a
direct extension of the shared polynomial constraint, not a
minimal-cardinality result.  The zero potential also supplies
an $O(T^4)$ upper bound in these calibrated units for any fixed
finite family of positive physical unit-mass strictly interior
tests of bounded rescaled geometry at this center, since the
same uniform curved fourth-order estimate applies.  No claim
is made for arbitrary metric variation, a general nonzero-Weyl
criterion, uncalibrated gains, state changes, or other comparator
operators.  All priors and thresholds are at fixed exterior
$M,r$, calibrated central frame, fixed local neighborhood and
cap.  The results are statements about exact retarded response
vectors and their separation, not a detector implementation
or a new sampling-cost theorem.

\section{Fourteen calibrated settings for a shared spacetime potential}
\label{sec:fourteen}

The sufficient spacetime menus of Section~\ref{sec:dyn} reconstruct a
quartic first-Born polynomial from 70 translated readings before
using an additional setting. Full reconstruction is not necessary
for separation. In the same positive unit-mass access class, with
the fixed radial profile of Section~\ref{sec:dyn-model}, we construct
seven translated pairs of each of two fixed timelike orientations.
A signed combination of their recorded scalars annihilates every
spacetime polynomial of total degree at most four in the actual
first-Born probability law. Independently, their individual readings
constrain the local affine Taylor polynomial, which suffices to
control the full nonlinear retarded remainder. The orientation
contrast of the physically normalized curved quartic survives.
This is an achievable setting count, not a lower bound on cardinality.

\subsection{Physical menu and statement of separation}
\label{sec:fourteen-model}

Retain the fixed exterior point $p$, $M>0$, $r>2M$, $f=1-2M/r$,
calibrated chart $x=(\tau,X)$ with $g(p)=\eta$ and $x(p)=0$, and
response \eqref{eq:reading}. The curved operator is $\Box_g$;
the flat comparator is $P_U=\Box_\eta-U(\tau,X)$, with a single
real smooth signed potential satisfying \eqref{eq:dyn-prior},
namely all original-chart derivatives through order five (including
order zero) are bounded by a fixed $K\ge0$ on the fixed open
neighborhood $\mathcal O_4$. A different legal potential may be
chosen for every $T$, but the same potential serves all settings
at that $T$. We use exactly the $O(4)$-radial example in
\eqref{eq:bump}: the smooth nonnegative coordinate unit-mass
$b(z)$ proportional to $\exp[-1/(1-|z|^2/\epsilon^2)]$ for
$|z|<\epsilon=1/16$, extended by zero. All results below hold for
this fixed actual profile without narrowing it.

Write $e_0=(1,0,0,0)$ and let $L_0$ act as the boost with
$c=5/4$, $s=3/4$ in the $(\tau,X_1)$ plane and as the identity
in the tangential plane. Thus the radial block of $L_0$ is
$\left(\begin{smallmatrix}c&s\\s&c\end{smallmatrix}\right)$,
$c^2-s^2=1$. Put $\Lambda=L_0^2$, whose radial block is
$\left(\begin{smallmatrix}17/8&15/8\\15/8&17/8\end{smallmatrix}\right)$,
so its velocity is $15/17$. For a physical orientation
$H_j\in\{I,\Lambda\}$ and dimensionless physical midpoint $c_j$,
the early and late centers are
\begin{equation}
 \begin{gathered}
 c_{j,\pm}=T(c_j\pm H_je_0/2),\qquad
 B^g_{j,\pm}(x)=\frac{T^{-4}b(H_j^{-1}(x-c_{j,\pm})/T)}{Z^g_{j,\pm}},\\
 Z^g_{j,\pm}=\int b(z)j_g(c_{j,\pm}+TH_jz)\dd^4z .
 \end{gathered}
 \label{eq:14-profile}
\end{equation}
Here $j_g=\sqrt{-\det g}$ and $\det H_j=1$; in the flat chart
$Z^\eta_{j,\pm}=1$. These are unit-scale pairs (central Minkowski
proper separation $T$) and both profiles have exactly unit
physical integral. They are the complete boosted or unboosted
shapes, not just translated center events with unboosted shapes.

Let $d_*=(u_*,v_*,0,0)$, $d_*'=(u_*,-v_*,0,0)$ and let
$e_2,e_3$ be the tangential coordinate unit vectors. The real
numbers $u_*>0$, $v_*<0$ and weights $\lambda,\mu_\perp$ are
specified exactly below. The complete menu $\mathcal N_{14}$ is
as follows; each $\pm$ denotes two separate settings. The last
column is solely a post-measurement linear-combination weight.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$H_j$ & Physical midpoint $c_j$ & Weight $w_j$ per row\\
\midrule
$\Lambda$ & $0$ & $1-\lambda-2\mu_\perp$\\
$\Lambda$ & $\pm L_0d_*$ & $\lambda/2$\\
$\Lambda$ & $\pm L_0e_2$ & $\mu_\perp/2$\\
$\Lambda$ & $\pm L_0e_3$ & $\mu_\perp/2$\\
$I$ & $0$ & $-(1-\lambda-2\mu_\perp)$\\
$I$ & $\pm L_0d_*'$ & $-\lambda/2$\\
$I$ & $\pm L_0e_2$ & $-\mu_\perp/2$\\
$I$ & $\pm L_0e_3$ & $-\mu_\perp/2$\\
\bottomrule
\end{tabular}
\end{center}
The weights within the two families sum to $+1$ and $-1$,
respectively. They do not alter the positive physical unit-mass
profiles in \eqref{eq:14-profile}. All 14 rows are retained, even
if a combination weight vanishes. No scale-two row is used.

\begin{theorem}[Fourteen-setting sharp separation]
\label{thm:fourteen}
For the calibrated physical menu $\mathcal N_{14}$ in
\eqref{eq:14-profile} and the table above, with the predetermined
shifts \eqref{eq:14-shifts} below, and every fixed $K\ge0$, there
exist $c_*,C_*,T_0>0$ depending only on the fixed geometry,
chart, profile, aperture, cap and menu, such that for $0<T\le T_0$,
\begin{equation}
 c_*T^4\le
 \inf_{U\ {\rm satisfying}\ \eqref{eq:dyn-prior}}
 \max_{j\in\mathcal N_{14}}
 \abs{R_j^{\Sch}(T)-R_j^{\flatmetric}(U,T)}
 \le C_*T^4 .
 \label{eq:14-gap}
\end{equation}
The infimum includes all allowed $T$-dependent potentials shared
across the complete menu. All rows are distinct, strictly interior,
positive physical readings. The settings and the combination
weights are fixed in rescaled coordinates by exact profile moments,
independently of the data and the competing potential.
\end{theorem}

\subsection{Centered spacetime first-Born moments}
\label{sec:fourteen-moments}

Use dimensionless flat spacetime variables and the centered base
pair with endpoints $-e_0/2+B_-$, $e_0/2+B_+$, where $B_\pm$ are
independent draws from $b$. Let
\[
 \Delta=e_0+B_+-B_-,\qquad M_c=(B_++B_-)/2,\qquad
 \ell^2=\Delta_0^2-|\Delta_{\rm sp}|^2>0 .
\]
The first-insertion probability for fixed endpoints $q',q$ is
$8\pi G_0(q-z)G_0(z-q')\dd^4z$, where
$G_0(t,X)=\delta(t-|X|)/(4\pi|X|)$. Indeed in the endpoint rest
frame the two transverse cone constraints place $z$ at the
midpoint time and on the sphere of radius $\ell/2$. The angular
integral of the two cone factors and the radial delta yield
$4\pi/(16\pi^2)\cdot1/2=1/(8\pi)$, so the probability is the
uniform sphere law. Lorentz covariance and affine translations
are exact for this law, and the two Green kernels of degree $-2$
with insertion volume of degree $4$ cancel under the common
rescaling by $T$. Averaging over the independent unit endpoint
profiles gives the centered probability $\nu$ of $Z=M_c+N$,
where $N$ conditionally has time zero and uniform spatial sphere
law in the rest frame of $\Delta$, transformed back to the base
chart. In particular the conditional mean is $M_c$.

The substitution $(B_+,B_-)\mapsto(-B_-,-B_+)$ preserves the
joint law and $\Delta$, negates $M_c$, and, together with $N\mapsto-N$,
shows that $\nu$ is centrally symmetric. Spatial $O(3)$ symmetry
then implies independent reflection of the time coordinate.
Introduce dual indeterminates $\xi=(t,x,y,z)$ (not event
coordinates), and in this paragraph and the stencil calculation
write $w^2=y^2+z^2$. For $n=0,1,2,3,4$ put
$S_n(\xi)=\mathbb E(\xi\cdot Z)^n$. We have $S_0=1$,
$S_1=S_3=0$, and the full quadratic and quartic moments take the form
\begin{equation}
 \begin{split}
 S_2&=a t^2+b_s(x^2+w^2),\\
 S_4&=p_4t^4+6q_4t^2(x^2+w^2)+3r_4(x^2+w^2)^2.
 \end{split}
 \label{eq:14-momform}
\end{equation}
Here $a=\mathbb E Z_0^2$, $b_s=\mathbb E Z_i^2$,
$p_4=\mathbb E Z_0^4$, $q_4=\mathbb E Z_0^2Z_i^2$ and
$r_4=\mathbb E Z_i^2Z_j^2$ for distinct spatial $i,j$.
The notation $b_s$ is a moment, not the bump $b$.

For explicit evaluation, let $m=\mathbb E B_i^2$ and
$k=\mathbb E B_i^2B_j^2$ for distinct indices in the four-dimensional
radial endpoint law. $O(4)$ symmetry gives $\mathbb E B_i^4=3k$,
and all odd-coordinate moments vanish. Put
\[
 I_n=\int_0^1\rho^{3+n}\exp[-1/(1-\rho^2)]\dd\rho,
 \qquad m=\frac{\epsilon^2 I_2}{4I_0},\quad
 k=\frac{\epsilon^4 I_4}{24I_0}.
\]
For a direct calculation of the conditional scalar moments, set
$h=\xi\cdot M_c$ and
\[
 J_\xi=\ell^2(-t^2+x^2+y^2+z^2)+(\xi\cdot\Delta)^2.
\]
The projection $\xi\cdot N$ is uniform on
$[-\sqrt{J_\xi}/2,\sqrt{J_\xi}/2]$ (the projection of a uniform
three-dimensional sphere onto any fixed spatial axis; a zero
projection is interpreted as a point mass). Conditional second
and fourth moments of $\xi\cdot Z$ are consequently
$h^2+J_\xi/12$ and $h^4+h^2J_\xi/2+J_\xi^2/80$.
Equivalently set $D_{ij}=\ell^2\eta_{ij}+\Delta_i\Delta_j$,
with ordinary coordinate components $\Delta_i$ contracted with
covectors (no lowering of the time index). The conditional second
moment of $N$ is $D_{ij}/12$ and the fourth is
$(D_{ij}D_{kl}+D_{ik}D_{jl}+D_{il}D_{jk})/240$.
Expansion using the independent endpoint moment rules gives
\begin{equation}
 \begin{aligned}
 a&=m, & b_s&=1/12+m/3,\\
 p_4&=3(k+m^2)/2, & q_4&=k/2-m^2/6+m/12,\\
 r_4&=1/240+m/10+(k+m^2)/10.
 \end{aligned}
 \label{eq:14-momvalues}
\end{equation}
For clarity, the calculation of a mixed fourth component is the
endpoint average of
\[
 M_{c,i}^2 M_{c,j}^2+
 \frac{M_{c,i}^2D_{jj}+M_{c,j}^2D_{ii}+4M_{c,i}M_{c,j}D_{ij}}{12}
 +\frac{D_{ii}D_{jj}+2D_{ij}^2}{240};
\]
it applies also for equal indices. For the quadratic components
one averages $M_{c,i}^2+D_{ii}/12$. These identities use the actual
radial smooth bump; the full moment polynomials are evaluated by
ordinary monomial expansion with the two independent copies of
$b$ (and can be reproduced exactly by the accompanying programs).

\subsection{Exact four-degree annihilator and real shifts}
\label{sec:fourteen-stencil}

Use an auxiliary linear calculation frame, mapped into the
physical chart by $L_0$. It does not change the coordinate prior
or the physical metric. In that frame the two centered laws are
$\nu_+=(L_0)_*\nu$, $\nu_-=(L_0^{-1})_*\nu$; under the map to the
physical chart these become $\Lambda_*\nu$ and $\nu$, respectively.
Reflection $\mathcal R:(\tau,X_1,X_2,X_3)\mapsto
(\tau,-X_1,X_2,X_3)$ exchanges the two auxiliary laws. Write
$\mathcal T_h$ for pushforward by translation by $h$. Define signed
measures
\begin{align*}
 D_0&=\nu_+-\nu_-,\\
 D_h&=\tfrac12(\mathcal T_h\nu_++\mathcal T_{-h}\nu_+
 -\mathcal T_{\mathcal Rh}\nu_--\mathcal T_{-\mathcal Rh}\nu_-)-D_0.
\end{align*}
They have mass zero and vanishing odd moments. For
$\mathcal W=D_0+\lambda D_{d_*}+\mu_\perp(D_{e_2}+D_{e_3})$,
the pushforward $(L_0)_*\mathcal W$ is exactly the weighted sum of
the physical first-insertion laws in the table. This identity
specifies the physical menu, rather than auxiliary boosts of the
prior or extra readings.

By substitution $(t,x)\mapsto(ct\pm sx,\pm st+cx)$ in
\eqref{eq:14-momform}, the second moments of the two auxiliary laws
are $A t^2+B x^2+C w^2\pm Ltx$, where
\[
 A=ac^2+b_ss^2,\qquad B=as^2+b_sc^2,\qquad C=b_s,\qquad
 L=2(a+b_s)cs>0 .
\]
Their fourth moment difference is $tx(Ft^2+Gx^2+Jw^2)$, with
\begin{align*}
 F&=8cs[p_4c^2+3q_4(c^2+s^2)+3r_4s^2],\\
 G&=8cs[p_4s^2+3q_4(c^2+s^2)+3r_4c^2],\\
 J&=24cs(q_4+r_4).
\end{align*}
If an even law is averaged over translations by $\pm h$, its
second moment polynomial increases by $(\xi\cdot h)^2$, and
its fourth by $6S_2(\xi)(\xi\cdot h)^2+(\xi\cdot h)^4$.
Consequently the quadratic moment of $D_{d_*}$ is $4u_*v_*tx$,
and its quartic moment is
\begin{multline*}
 tx\big[(24u_*v_*A+12Lu_*^2+8u_*v_*u_*^2)t^2\\
 +(24u_*v_*B+12Lv_*^2+8u_*v_*v_*^2)x^2+24u_*v_*Cw^2\big].
\end{multline*}
For $D_{e_2},D_{e_3}$ the quadratic moments vanish and the
quartic moments are $12Ltxy^2$, $12Ltxz^2$, respectively.
Put $f_1=F/L-12A$, $g_1=G/L-12B$ (distinct from the metric
factor $f$). Our exact calibration is
\begin{equation}
 \begin{gathered}
 \rho_*=-\sqrt{f_1/g_1},\qquad
 u_*=\tfrac12\sqrt{f_1-6L\rho_*},\qquad v_*=u_*/\rho_*,\\
 \lambda=-L/(2u_*v_*),\qquad
 \mu_\perp=-(J-12LC)/(12L).
 \end{gathered}
 \label{eq:14-shifts}
\end{equation}
When these are real and $u_*v_*\ne0$, the quadratic coefficient
of $\mathcal W$ is zero. After substituting the weights, the
quartic coefficient is
\[
 Ltx\big[(f_1-6Lu_*/v_*-4u_*^2)t^2+
 (g_1-6Lv_*/u_*-4v_*^2)x^2\big].
\]
The first parenthesis is zero by \eqref{eq:14-shifts}; dividing
its zero identity by $\rho_*^2=f_1/g_1$ gives the second.
The transverse term has canceled by the choice of $\mu_\perp$.
Thus every homogeneous moment polynomial of degrees zero through
four vanishes, with all mixed coefficient identities obtained by
polarization (multinomial coefficients are nonzero). This proves
annihilation of every polynomial of total degree at most four,
not only separate coordinate powers. Pushforward by the
invertible $L_0$ preserves the polynomial assertion in the
original chart. Writing $\nu_j$ for the actual physical rescaled
first-insertion law of row $j$, we obtain
\begin{equation}
 \sum_{j\in\mathcal N_{14}}w_j\int P(z)\dd\nu_j(z)=0
 \qquad(\deg P\le4).
 \label{eq:14-annihilation}
\end{equation}

\paragraph{Exact existence of the shifts.}
Set $a_0=1/1024$, $b_0=1/12$, $b_1=b_0+a_0/3$.
Because $4m=\mathbb E|B|^2\le\epsilon^2$, we have
$0\le a\le a_0$, $b_0\le b_s\le b_1$.
Every midpoint component satisfies $|M_{c,i}|\le1/16$;
conditional sphere projections give
$|N_0|\le|\Delta_{\rm sp}|/2\le1/16$ and
$|N_i|\le\Delta_0/2\le9/16$ for spatial $i$.
Thus $|Z_0|\le1/8$, $|Z_i|\le5/8$ and
$0\le p_4\le a_0/64$, $0\le q_4\le25a_0/64$.
For spatial $i$, let $W=\ell^2+\Delta_i^2\le\Delta_0^2$,
so $\mathbb E W=1-2a$ by endpoint symmetry. Conditional second
and fourth moments of $N_i$ are $W/12$ and $W^2/80$.
Using $\mathbb E Z_i^4=3r_4$, positivity of the even midpoint
terms and Jensen's inequality gives the lower bound
$r_4\ge r_0=(1-2a_0)^2/240$. For the upper bound,
$\Delta_0=1+\zeta$ with $|\zeta|\le1/8$,
$\mathbb E\zeta^2=2a$, vanishing odd moments, and
$\mathbb E\Delta_0^4\le1+12a_0+2a_0/64$.
Moreover $\mathbb E M_{c,i}^2=a/2$,
$M_{c,i}^4\le M_{c,i}^2/256$, and $W\le81/64$.
The three even terms of the fourth moment give
\begin{equation*}
 r_0\le r_4\le r_1=\frac13\left[
 \frac{1+12a_0+2a_0/64}{80}+
 \frac{6(a_0/2)(81/64)}{12}+\frac{a_0/2}{256}\right].
\end{equation*}
For $(X,Y)=(c^2,s^2)$ the bounds below enclose $f_1$; for
$(X,Y)=(s^2,c^2)$ they enclose $g_1$:
\begin{align*}
 &\frac{12r_0 Y}{a_0+b_1}-12(a_0 X+b_1 Y)\\
 &\quad\le\frac{4[p_4 X+3q_4(c^2+s^2)+3r_4 Y]}{a+b_s}
                  -12(aX+b_sY)\\
 &\quad\le\frac{4[(a_0/64)X+3(25a_0/64)(c^2+s^2)+3r_1Y]}{b_0}
                 -12b_0Y .
\end{align*}
With $c=5/4,s=3/4$ these rational lower and upper bounds are,
respectively,
\[
 \begin{array}{c|cc}
 &\text{lower}&\text{upper}\\ \hline
 f_1&-5367333/21299200&-31053/327680\\
 g_1&-558653/851968&-31033/65536
 \end{array}
\]
In particular $-26/100<f_1<-9/100$ and
$-66/100<g_1<-47/100$. Also $L\ge2b_0cs=5/32$, so
$36L^2\ge225/256>(26/100)(66/100)>f_1g_1$.
Since both $f_1,g_1<0$, this is exactly the strict square
inequality implying $6L\sqrt{f_1/g_1}>-f_1$. Therefore the
radicand $f_1-6L\rho_*$ is positive and \eqref{eq:14-shifts} gives
$u_*>0$, $v_*<0$. All shifts and weights are finite and fixed.
The proof uses interval bounds on the actual profile, not numerical
moment tuning. Fixed rounding of the shifts is not asserted to
preserve the exact identities.

Within each family the seven center translations are distinct
because $u_*v_*\ne0$ and the two transverse directions are distinct;
across families the physical endpoint center separations are
different. This proves the count of fourteen physical settings.
The zero midpoint and the four midpoints
$L_0d_*,L_0d_*',L_0e_2,L_0e_3$ occur in the actual table;
the matrix with the four nonzero midpoints as columns has
determinant $-2u_*v_*\ne0$. This will supply the affine constraint
from individual readings. The absolute combination-weight sum is
\begin{equation}
 W_*=\sum_j|w_j|=2(|1-\lambda-2\mu_\perp|+|\lambda|+2|\mu_\perp|)
 \ge2.
 \label{eq:14-weight}
\end{equation}

\subsection{Strict interior supports and surviving curved quartic}
\label{sec:fourteen-curved}

Every base endpoint difference has $7/8\le\Delta_0\le9/8$,
$|\Delta_{\rm sp}|\le1/8$. The fixed proper orthochronous boost
$\Lambda$ carries this compact set into the strict future cone;
translations cancel in differences. All rescaled supports in the
finite table are bounded. The straight coordinate segments joining
each endpoint pair are thus strictly future timelike for small $T$
by the uniform margin and smoothness of $g$ at $p$. Choose a fixed
causally convex normal neighborhood containing the supports for
small $T$. The direct term of \eqref{eq:had} vanishes exactly on
every product support, and the curved response is the physical
average of the smooth tail $V$, not a direct-front signal.
The flat direct term is absent for the same reason.

In the convention $P G_{\rm ret}=-\delta_g$ and response
\eqref{eq:reading}, the established full-tail quartic
\eqref{eq:quartic} is
\begin{align*}
 H&=-\frac{3M^2 f}{2240r^8},\\
 Q_4(d,u,w)&=H(5d^4+18d^2w^2-6d^2u^2+3w^4-6u^2w^2+u^4),
\end{align*}
where now $d=\tau-\tau'$, $u=X_1-X_1'$, and
$w^2=(X_2-X_2')^2+(X_3-X_3')^2$ are physical event differences.
This is the combined full tail, not an individual coincidence
coefficient. In particular the corrected Anderson--Hu table
\cite{andersonhu,aherr1,aherr2} has tail denominator $8\pi$;
converting to the $4\pi$ convention of \eqref{eq:had} divides the
already corrected entries by two once. Using
$\delta t=d/\sqrt f$, $\delta r=\sqrt f\,u$ and
$c_\gamma=-w^2/(2r^2)+O(T^3)$ gives the coefficients above,
including $5H=-3M^2f/(448r^8)$, consistent with
\cite{ownongeo}. The lower degrees cancel in the full vacuum
tail as shown in Section~\ref{sec:curv}; the finite Taylor
remainder $O(T^5)$ is uniform on the bounded rescaled supports.

In \eqref{eq:14-profile} the rescaled physical probability density
of either curved endpoint is $b(z)j_g(c_{j,\pm}+TH_jz)/Z^g_{j,\pm}$.
Smoothness and $j_g(p)=1$ give $|j_g-1|\le C_j T$ with one fixed
bound on the finite supports, and $|Z^g_{j,\pm}-1|\le C_jT$.
For $C_jT\le1/2$ the ratio $j_g/Z^g_{j,\pm}$ differs from one by
at most $4C_jT$. Hence the product probability changes a leading
$O(T^4)$ integrand only by $O(T^5)$; the profiles are exactly
normalized at every $T$. Common translations do not change
leading endpoint differences. With $A_-=\mathbb E_b Q_4(\Delta)$
and $A_+=\mathbb E_b Q_4(\Lambda\Delta)$ in dimensionless variables,
\begin{equation}
 R_j^{\Sch}(T)=A_\pm T^4+O(T^5)
 \label{eq:14-curvedrows}
\end{equation}
for each physical orientation, uniformly over the finite menu.

To see the contrast, in dimensionless difference variables put
$s_0=d^2-u^2$. Then $Q_4/H=5s_0^2+4s_0u^2+18s_0w^2+
12u^2w^2+3w^4$. The boost preserves $s_0,w^2$ and replaces
$u$ by $(17/8)u+(15/8)d$. Radial reflection symmetry of the
endpoint law kills the cross term proportional to $ud$. Thus
\begin{equation}
 A_+-A_-=H(225/64)\mathbb E_b[(4s_0+12w^2)(u^2+d^2)].
 \label{eq:14-curvedboost}
\end{equation}
The support implies $s_0\ge3/4$, $d^2\ge49/64$, so
$G_*:=|A_+-A_-|\ge |H|(225/64)\,3\,(49/64)>0$.
Since the two families have total weights $+1$ and $-1$,
\begin{equation}
 \sum_j w_jR_j^{\Sch}(T)=(A_+-A_-)T^4+O(T^5).
 \label{eq:14-curvedsum}
\end{equation}
No normalization correction can cancel this leading contrast.

\subsection{All-order retarded remainder and affine bootstrap}
\label{sec:fourteen-nonlinear}

The uniform estimate of Lemma~\ref{lem:dyn-born} applies to this
new finite menu. For completeness we establish the local bound
with all nonlinear orders for its actual supports. Fix a
Euclidean rescaled ball $B_R$ containing all endpoints and all
their relevant flat causal intervals. This exists because
coordinate time is bounded in rescaled variables and the spatial
displacement of an intermediate event from the early endpoint
is no more than its elapsed coordinate time. Fix a common upper
bound $D$ on rescaled endpoint time separation. Take $T$ small so
$TB_R\subset\mathcal O_4$. Every Taylor segment from the origin to
a point of $TB_R$ remains inside $\mathcal O_4$. Write
$S_T=\sup_{z\in B_R}|U(Tz)|\le K$.

For $L_{\rm wave}=\partial_\tau^2-\Delta_X$, the flat retarded
kernel satisfies $(L_{\rm wave}+U)G_U=\delta$. Choose a smooth
bounded extension of $U$ agreeing near the compact local causal
intervals; finite speed makes all the measured pairings independent
of the extension. On a finite time slab of length $L_{\rm slab}$,
the free sine propagator on spatial $L^2$ has norm bounded by
the time lag. Multiplication by the extension is bounded, so
time-ordered iteration of $G_0U$ is dominated by convolution
powers of the causal scalar kernel $t\mathbf1_{t\ge0}$. The
integrated operator norm of its $m$th iterate is at most
$\norm{U_{\rm ext}}_\infty^mL_{\rm slab}^{2m}/(2m)!$,
also on slab $L^2$ by Young's inequality. Consequently
$G_U=\sum_{m\ge0}(-1)^mG_0(UG_0)^m$ converges in operator norm,
solves the causal integral equation and is the actual retarded
inverse by uniqueness. Compact smooth endpoint tests are in
slab $L^2$ for each fixed $T$. This does not assume stationarity,
positivity or smallness of $U$.

For strict future timelike pairs the positive free convolutions
are
\begin{equation*}
 G_0^{*(m+1)}=\frac{(\Delta\tau^2-|\Delta X|^2)^{m-1}}
 {4\pi\,2^{2m-1}(m-1)!m!},\qquad m\ge1.
\end{equation*}
The base $1/(8\pi)$ is the cone-intersection integral above.
Distributionally $L_{\rm wave}\theta(\tau-|X|)=
2\delta(\tau-|X|)/|X|$ and for integer $k\ge1$,
\[
 L_{\rm wave}\big[\theta(\tau-|X|)(\tau^2-|X|^2)^k\big]
 =4k(k+1)\theta(\tau-|X|)(\tau^2-|X|^2)^{k-1}.
\]
The characteristic boundary contributes no extra cone term
for $k\ge1$ and the small-tip flux vanishes; the causal
recurrence and retarded uniqueness yield the displayed
normalization. All ordered insertions lie in the endpoint causal
interval. Absolute values of actual signed-potential products
are thus bounded by $S_T^m$ times the corresponding iterated
positive cone measure; no products of singular distributions
at coincident external events are invoked. Pairing with positive
unit-mass tests and the factor $-4\pi$, the free term is zero,
the first term is $+1/2$ of the probability average, and the
$m$th contribution obeys
\begin{equation*}
 |R_j^{(m)}|\le
 \frac{S_T^m(D^2T^2)^{m-1}}{2^{2m-1}(m-1)!m!}\qquad(m\ge1).
\end{equation*}
The $m=2$ bound is $S_T^2D^2T^2/16$; consecutive majorant ratios
for $m\ge2$ are $D^2T^2S_T/[4m(m+1)]\le1/24$ when
$D^2T^2S_T\le1$. Absolute convergence of the smeared sum agrees
with the actual inverse by the slab argument. Thus uniformly
on the fourteen rows, with $C_B=D^2/8$,
\begin{equation}
 R_j^{\flatmetric}(U,T)=\tfrac12\int U(Tz)\dd\nu_j(z)+e_j,
 \qquad |e_j|\le C_BT^2S_T^2 .
 \label{eq:14-born}
\end{equation}
The smallness condition holds uniformly under $S_T\le K$ for
small $T$. The raw bound $O(K^2T^2)$ alone is not enough
against the quartic target.

Let $E_T=\max_j|R_j^{\Sch}(T)-R_j^{\flatmetric}(U,T)|$.
Consider any attempted close fit $E_T\le B_*T^4$ for a fixed
finite $B_*>0$. By \eqref{eq:14-curvedrows}, every individual
flat reading is then $O(T^4)$, uniformly in the potential.
Taylor's formula on $B_R$ in the original chart gives
$U(Tz)=U(0)+T\nabla U(0)\cdot z+O(KT^2)$.
The exact first moment of $\nu_j$ is $c_j$ by the centered
mean-zero probability and its physical translation and boost.
Using \eqref{eq:14-born} with $S_T\le K$, we obtain from each
individual reading
\begin{equation}
 \abs{U(0)+T\nabla U(0)\cdot c_j}\le C_{\rm aff}T^2 .
 \label{eq:14-affine}
\end{equation}
The zero-center row bounds $|U(0)|\le C_{\rm aff}T^2$.
The four independent actual midpoints from the table have
fixed determinant $-2u_*v_*\ne0$, so their four inequalities
give $T|\nabla U(0)|\le C T^2$ by a fixed inverse matrix.
Taylor's formula again on the entire ball yields
\begin{equation}
 S_T\le C_{\rm loc}T^2,\qquad
 |e_j|\le C_B C_{\rm loc}^2 T^6 .
 \label{eq:14-bootstrap}
\end{equation}
Both constants are uniform over all attempted close fits,
including $T$-dependent potentials. No derivative measurement
or reconstruction of the full quartic jet is needed. The
remainder in \eqref{eq:14-bootstrap} is the sum of \emph{all}
orders $m\ge2$, not just its leading nonlinear term.

\subsection{Proof of sharp separation and deterministic precision}
\label{sec:fourteen-proof}

\begin{proof}[Proof of Theorem~\ref{thm:fourteen}]
The calibrated settings and their support properties have already
been established. Take $B_*=G_*$ in the bootstrap. If
$E_T>G_*T^4$, the desired lower bound follows immediately.
Otherwise \eqref{eq:14-bootstrap} applies. With multiindices in
the original four-dimensional chart define
\[
 P_T(z)=\sum_{|\beta|\le4}\frac{T^{|\beta|}\partial^\beta U(0)}{\beta!}
 z^\beta .
\]
The $C^5$ cap and $|z|_1\le2R$ give the uniform remainder
$|U(Tz)-P_T(z)|\le K(2R)^5T^5/5!$. The exact annihilation
\eqref{eq:14-annihilation} removes every coefficient of $P_T$
without estimating it. Hence \eqref{eq:14-born},
\eqref{eq:14-weight} and \eqref{eq:14-bootstrap} give
\[
 \abs{\sum_j w_jR_j^{\flatmetric}(U,T)}\le
 W_*\left[\frac{K(2R)^5T^5}{2\cdot5!}
               + C_B C_{\rm loc}^2 T^6\right].
\]
Combining with the actual curved sum \eqref{eq:14-curvedsum}
yields $G_*T^4\le W_*E_T+C T^5$ with a uniform fixed $C$ for
$T\le1$. Decrease $T_0$ to enforce $CT_0\le G_*/2$ and all
previous support and remainder thresholds. Then
$E_T\ge G_*T^4/(2W_*)$ for close fits. Together with the other
case this permits $c_*=\min\{G_*,G_* /(2W_*)\}>0$.
This is a uniform bound for every allowed potential at each
$T$, before taking the infimum. For the upper bound the legal
zero potential has exactly zero interior readings, while
\eqref{eq:14-curvedrows} gives $O(T^4)$ for every curved row.
This also covers $K=0$ and proves \eqref{eq:14-gap}.
\end{proof}

For deterministic comparison errors, let the observed curved
and candidate flat vectors differ from their actual vectors
by errors whose two sup norms sum to at most $\eta(T)$ (one
can be zero). The observed sup discrepancy $E_T^{\rm obs}$
satisfies $|E_T^{\rm obs}-E_T|\le\eta(T)$ for every candidate,
without any cancellation hypothesis on errors. If
$E_T^{\rm obs}\le B_*T^4$ and $\eta(T)\le B' T^4$ with fixed
$B_*,B'$, the individual-row argument above applies with
$B_*+B'$ in place of $B_*$: the affine constraint and full
$O(T^6)$ nonlinear bound remain uniform even for adversarial
errors and potentials. In particular the exact gap can decrease
by at most $\eta(T)$, so it remains positive of order $T^4$
if $\eta(T)\le c_*T^4/2$. Equivalently errors at most
$\eta_0(T)<c_*T^4/2$ per vector give disjoint enlarged hypothesis
sets when the same bound is allowed on each hypothesis.
No absolute noise tolerance independent of scale, rounded
calibration robustness, or stochastic sampling claim is made.

Theorem~\ref{thm:fourteen} reduces the sufficient count for the
symmetric-profile two-orientation access class, using a different
fixed finite boost and new translations. It neither contradicts
Theorem~\ref{thm:dyn-oldalias} for the literal original 36 rows
nor changes the 71-row constructions of
Theorem~\ref{thm:dyn-separation}. It does not assert that a
translation-only fourteen-setting menu works, that the boost or
the count is minimal, or that exact coefficients persist under
fixed rounding. The derivative prior, geometry, common potential,
positive profiles and normalization remain fixed. The result is
about exact retarded scalar responses, not a new field equation,
freely adjustable gain, or experimental apparatus.

\section{Relation to prior results and scope}\label{sec:scope}
The established local expansion of the full scalar tail is an
input. Its quartic here is the known vacuum Schwarzschild
coefficient in physical static-chart units. In particular
its central time-direction magnitude is proportional to
$M^2f/r^8$ rather than simply the coincidence invariant
$M^2/r^6$. The operational statement is the uniform finite
classification inequality with a real shared flat nuisance
and the specified bounded-jet prior. It relies on positivity,
translated support geometry, exact retarded propagation and
the coupled Taylor constraint, not on direct knowledge of
the local curvature invariants from the measurements.

The spacetime extension in Section~\ref{sec:dyn} uses the same
established quartic input and the same local-magnitude mechanism;
it adds the time-dependent first Born law and spacetime polynomial
constraint. Its exact inherited-menu alias is a distinct statement
about loss of separation, not a new curvature coefficient.

Section~\ref{sec:fourteen} shows that the seventy translated
readings used for quartic reconstruction are not necessary for
separation in the stated symmetric-profile two-orientation access
class. Its fourteen calibrated settings have both a polynomial
annihilator for the first-Born term and enough independent physical
midpoints to control the actual local potential. The resulting
curved contrast survives the exact physical volume normalization
and the full nonlinear comparison. This is a sufficient count
using a particular fixed finite boost and exact calibrated shifts,
not a cardinality lower bound or a statement for translation-only
menus.

In the closest earlier FLRW work, the published integrated Revision~6
\cite[Secs.~7, 9--11]{j191public} studies a known spatially flat FLRW metric and
the conformally rescaled wave operator
$\partial_t^2-\Delta+a(t)^2[U(X)+cR(t)]$, with
$c=\xi-1/6$ unknown. For a fixed earlier compact source and finitely
many fixed real smooth compactly supported unit-norm late tests,
Sections~9 and 10 establish exact aliases at distinct legal interior
couplings for generic finite menus and every pair, respectively.
Section~11 establishes a simultaneous exact alias for every fixed
finite menu in its sufficiently short one-sided monotone window.
Its proof uses differentiated rank identities, resonant high-frequency
variations and local nonlinear continuation, with no
menu-independent coupling-gap bound. The richer access
separation statements there are consistent with these aliases.

The present comparison differs in all the relevant respects:
the nonzero curved geometry is fixed and compared to flat
space, the legal competing potential has a common uniform
spatial $C^5$ cap in the static theorem and a spacetime $C^5$
cap in Sections~\ref{sec:dyn} and~\ref{sec:fourteen}, the separating
menus include translated pairs with either a second scale or a
second timelike orientation, and every source--readout pair
of endpoints is strictly timelike. The FLRW alias theorem
has no such derivative prior and allows two distinct static
potentials in the competing coupling models. Neither result
negates the other. In particular the present cap is not
claimed to preclude a local alias for arbitrarily small
continuous coupling changes in the FLRW model. The cited publicly available integrated Revision~6 contains both
the earlier finite-menu and pairwise results and the all-finite extension.

The uniformity is at fixed $M>0,r>2M$, not joint with a vanishing
mass or approach to the horizon. The comparator is one shared
real signed scalar potential, static in Theorem~\ref{thm:main}
and time-dependent with a fixed spacetime bounded-jet prior in
Sections~\ref{sec:dyn} and~\ref{sec:fourteen}. In that larger class,
Theorem~\ref{thm:dyn-oldalias} gives exact overlap of the original
36-setting records for every fixed $K>0$ and sufficiently small
$T$; for $K=0$ the inherited separation remains of order $T^4$.
Theorem~\ref{thm:dyn-separation} recovers sharp separation with
71 settings, and Theorem~\ref{thm:fourteen} establishes the same
sharp order with 14 different unit-scale settings (seven for
each of two fixed orientations). Neither count is claimed to be
necessary. There is no general fixed finite-menu no-go theorem.
The center clock and spatial frame are calibrated at $p$;
the coordinate derivative prior is fixed in the stated chart,
and the boosted unit pairs have the same leading central
proper separation, not identical arbitrary off-center clocks.
Uncalibrated gains, arbitrary competing or dynamical metrics,
state-dependent interactions and unrestricted jets are not
encompassed. The metric calibration is already a premise,
not an additional witness. A fixed absolute noise threshold
prevents arbitrarily small-scale discrimination in the
separating menus, and the exactly aliased menu cannot
discriminate even noiselessly in the enlarged scalar class.

For the fourteen-setting menu deterministic comparison errors
must be sufficiently small relative to the vanishing $T^4$
gap; the exact moment identities are not asserted to survive
fixed rounding of the shifts or weights. The finite boost $15/17$
is a fixed model choice, with no assertion of optimality or
implementation feasibility.
There is no claim of optimal number of settings,
experimental feasibility, a new finite-shot theorem, or a
general theorem detecting curvature from scalar waves.
The direct extension of the sharp finite-menu order and the
exact failure of the original menu are specific to the
prescribed comparison.

\section*{Reproducibility}
The two accompanying exact arithmetic programs reproduce the
original and audit diagnostics for the corrected quartic,
wave trace, positivity and node interpolation; the audit also
checks the independent static coefficient and the convolution
recurrence. The accompanying original and audit diagnostic scripts are preserved
with their source checksums in the supplementary archive. These tests are algebraic
consistency checks, not numerical substitutes for the primary
coefficients or the analytic retarded and uniformity proofs.
The README gives the commands and provenance.

The dynamic-nuisance section uses the accompanying original and
independent audit diagnostics for spacetime interpolation,
first-moment invertibility, radial-boost moments, and the
nonlinear and physical-norm scaling exponents. The independent
averaged-map stress test uses auxiliary rational probability laws;
the analytic determinant proof applies to the actual physical
Born law. These diagnostics do not numerically solve the
Schwarzschild retarded equation or prove the exact nonlinear
alias by computation; the proof is in Section~\ref{sec:dyn}.

The fourteen-setting section additionally uses the original
and independent exact diagnostics for the actual centered
spacetime first-Born moments, all fourteen physical rows, the
polynomial annihilator through degree four, exact shift intervals,
affine determinant, curved orientation contrast and retarded
convolution bounds. The independent diagnostic enumerates each
physical row and checks its raw moment polynomials before
combining them. The analytic support, calibration, affine
bootstrap and all-order retarded estimates are in
Section~\ref{sec:fourteen}; neither program is a numerical PDE
solver. The optional radial-profile quadrature is illustrative,
not an exact calibration or a proof by sampling.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{refs}
\end{document}